\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\eps}{\varepsilon}
\newcommand{\curl}{\operatorname{curl}}
\renewcommand{\div}{\operatorname{div}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\cD}{\mathcal D}
\newcommand{\cU}{\mathcal U}
\newcommand{\cP}{\mathcal P}
\newcommand{\cM}{\mathcal M}
\newcommand{\cT}{\mathcal T}
\newcommand{\cE}{\mathcal E}
\newcommand{\cR}{\mathcal R}
\newcommand{\OH}{\mathsf H}
\newcommand{\OV}{\mathsf V}
\newcommand{\pA}{\mathsf A}
\newcommand{\pB}{\mathsf B}
\newcommand{\pM}{\mathsf M}
\newcommand{\src}{\varsigma}
\newcommand{\hor}{\mathrm{hor}}

\title[A returning flow that changes a magnetic field]{A returning flow that changes a magnetic field\\ at vanishing resistance}
\author{Chris Ozols}
\date{January 3, 2027}

\begin{document}

\begin{abstract}
In a smoothly moving fluid without electrical resistance, a magnetic field returns to its initial state whenever every fluid particle returns to its starting point. We ask whether this remains true in the limit of small resistance if the velocity is only continuous. For a passive scalar such as a dye it does, provided that the particle paths are unique. For the magnetic field it does not. We construct one continuous, divergence-free velocity on the periodic unit cube and the time interval $[0,1]$ such that through every point at every time there is exactly one particle path, forward and backward, and every particle is back at its starting point at time one. We also construct one smooth mean-zero function $f(x,y)$, not identically zero, and a sequence of resistances that decreases to zero. At each of these resistances the induction equation with this velocity and the initial field $B_0=f(x,y)\,e_z$ has exactly one energy solution. The energies are bounded uniformly in time and along the sequence, and the total electrical heat tends to zero. But at time one the solutions converge in $L^2$ to $B_0+\frac{2\pi}{3000}\cos(2\pi x)\,e_z$. The velocity is prescribed, and nothing is shown for resistances outside the sequence. The theorem has been proved formally in Lean~4. The question and the proofs were found by AI systems, as described in the paper.
\end{abstract}

\maketitle

\section{Introduction}

A conducting fluid carries a magnetic field $B$ with it. We consider a field that is too weak to act back on the fluid. Then the velocity $u$ is given, with $\div u=0$, and $B$ solves the induction equation
\begin{equation}\label{eq:ind}
\partial_tB=\curl(u\times B)+\eta\Delta B,\qquad \div B=0,\qquad B(0)=B_0,
\end{equation}
here on the periodic unit cube $\T^3=\R^3/\Z^3$ and for $0\le t\le1$. The number $\eta>0$ is proportional to the electrical resistance, and we call it the resistance. With the norm of $L^2(\T^3)$, the energy is $\|B(t)\|^2$ and the total electrical heat is $\eta\int_0^1\|\curl B\|^2\,dt$.

If $\eta=0$ and $u$ is smooth, then the field is frozen into the fluid: it is carried by the particles and stretched by the derivative of the particle map. If every particle is back at its starting point at time one, then so is the field. \emph{Does the field still return in the limit $\eta\to0$ if $u$ is only continuous, the particle paths are unique, the energy stays bounded and the heat tends to zero?}

For a passive scalar the answer is yes. Drivas and Eyink~\cite{DE17} proved that a scalar can keep dissipating at vanishing diffusivity only if the particle paths, perturbed by the diffusion, stay random in the limit. If $u$ is continuous and the paths are unique, then the perturbed paths converge to the unperturbed ones by compactness, and the scalar converges to the transported one. A magnetic field is also stretched. For smooth velocities a formula of Eyink~\cite[(30)]{Eyi11} expresses it as an average of initial vectors that are carried along the perturbed paths and stretched on the way. If $u$ is only continuous, uniqueness of the paths makes the positions converge, but it does not control the stretching. The question is whether this matters for a flow that returns. It does.

We call $B$ an \emph{energy solution} of~\eqref{eq:ind} if $B\in C([0,1];L^2(\T^3;\R^3))$, $B(0)=B_0$, $\div B(t)=0$ in the sense of distributions for all $t$, the weak gradient $\nabla B$ is square-integrable on $[0,1]\times\T^3$, and for all $t\in[0,1]$, all smooth $\varphi\colon\T^3\to\R$ and $i=1,2,3$
\begin{equation}\label{eq:weak}
\int_{\T^3}\bigl(B_i(t)-B_{0,i}\bigr)\varphi\,dx=\int_0^t\!\int_{\T^3}\sum_{k=1}^3\bigl(u_kB_i-u_iB_k-\eta\,\partial_kB_i\bigr)\partial_k\varphi\,dx\,ds .
\end{equation}
This is the weak form of~\eqref{eq:ind}, because $\curl(u\times B)_i=\sum_k\partial_k(u_iB_k-u_kB_i)$.

\begin{theorem}\label{thm:main}
There are a velocity $u$, a function $f$ and numbers $\eta_1>\eta_2>\dots>0$ with $\eta_j\to0$ that have the following properties.
\begin{enumerate}
\item[(a)] The map $u\colon[0,1]\times\T^3\to\R^3$ is continuous, and $\div u(t)=0$ in the sense of distributions for every $t$.
\item[(b)] Regard $u$ as a periodic function on $\R^3$. For every $t_0\in[0,1]$ and $x_0\in\R^3$ there is exactly one continuous path $\xi\colon[0,1]\to\R^3$ with $\xi(t_0)=x_0$ and $\xi(t)=\xi(0)+\int_0^tu(s,\xi(s))\,ds$ for all $t\in[0,1]$. It satisfies $\xi(1)=\xi(0)$.
\item[(c)] The function $f\colon\T^2\to\R$ is smooth, has mean zero and is not identically zero. Let $B_0(x,y,z)=f(x,y)\,e_z$.
\item[(d)] For every $j$ the induction equation~\eqref{eq:ind} with $\eta=\eta_j$ has exactly one energy solution $B^j$.
\item[(e)] $\sup_j\sup_{0\le t\le1}\|B^j(t)\|<\infty$, and $\eta_j\int_0^1\|\curl B^j\|^2\,dt\to0$ as $j\to\infty$.
\item[(f)] $B^j(1)\to B_0+\frac{2\pi}{3000}\cos(2\pi x)\,e_z$ in $L^2(\T^3)$ as $j\to\infty$.
\end{enumerate}
\end{theorem}

The velocity and the initial field do not depend on $j$. In (b) the path returns on $\R^3$, not only on $\T^3$.

\subsection*{Idea of the proof}
Up to small terms all fields in the construction are vertical, $B=p\,e_z$. Let the horizontal layers of the fluid slide sideways, in both horizontal directions, by small amounts that alternate very rapidly with the height~$z$. This tilts the field and creates small horizontal components that alternate just as rapidly. If we undid the motion at once, they would disappear. Instead we wait for a short time. In this time the resistance removes the rapidly alternating components and hardly anything else. Then we undo the motion. The particles are back, but the way out and the way back each leave behind the same tiny horizontal field that does not alternate with the height. Next, neighboring columns of fluid move up and down by slightly different amounts. The columns are so thin that even a short motion of this kind has a large gradient, and it turns the tiny horizontal field into a change of $p$ of a fixed size. The vertical motions add up to zero, so they also return the particles. That small helical motions together with weak diffusion produce a mean field is an old observation. It is the alpha effect of dynamo theory, see Section~\ref{sec:provenance} for references.

The changes that can be made in this way are derivatives of rapidly oscillating functions, and they have no large-scale part. To obtain a wave as wide as the cube we make each change while the fluid is displaced by a horizontal shear, and do this for three shifted copies of the shear. When the shears are undone, the rapid oscillations of the three changes cancel, and what remains is the slow function $\partial_xF$ with $F=\sin(2\pi x)/3000$. Each of the changes needed here can in turn be produced by the same device at a much finer scale. This gives a tree of shears with infinitely many levels. At the resistance $\eta_n$ the small motions at level~$n$ do the work. The coarser ones act as if there were no resistance and undo themselves. The finer ones are so fast in space that they hardly change the field at the resistance $\eta_n$. In this way one velocity serves all $\eta_n$.

Two points need care. First, every insertion of small motions leaves small horizontal errors, and a later vertical motion multiplies a horizontal error by a large factor. A reflection symmetry of the small motions shows that the dangerous part of these errors averages to zero (Lemma~\ref{lem:cancel}). Second, the particle paths must be unique although $u$ is not Lipschitz. The displacement caused by all levels from $j$ on tends to zero with $j$, and every shear is undone exactly. This determines each path (Section~\ref{sec:paths}).

\subsection*{Limits of the result}
The velocity is prescribed. We say nothing about the forces that drive it or about the action of the field on the fluid. The bounds and the limit hold along the constructed sequence of resistances, and between these values nothing is shown. We show no H\"older exponent for $u$, and we do not know whether $u$ can be H\"older continuous in such an example. Some roughness in space is necessary. Suppose that the Lipschitz constant $\operatorname{Lip}(u(t))$ in space is integrable in time. Then the energy and the heat are bounded for $0<\eta\le1$. By~\eqref{eq:weak}, with the last term integrated by parts, the functions $t\mapsto\int_{\T^3}B_i(t)\varphi\,dx$ have Lipschitz constants that do not depend on $\eta$. So every sequence $\eta\to0$ has a subsequence along which the solutions converge weakly in $L^2$ at every time, and the limit solves the equation with $\eta=0$. Bounded solutions of that equation in $L^2$ are unique by the commutator argument of DiPerna and Lions~\cite{DL89}, because the additional term satisfies $|(B\cdot\nabla)u|\le\operatorname{Lip}(u(t))\,|B|$. The field transported by the flow is such a solution. So if the particles return, then the solutions at time one converge weakly to $B_0$. Finally, $u$ depends on all three space variables. We do not treat the case in which neither $u$ nor $B_0$ depends on $z$.

\subsection*{Related work}
The closest result we know is due to Del Nin, Faraco, Lindberg and Mengual~\cite[Theorem~1.7]{DFLM26}. For given smooth $\bar u$ and $\bar B$ they construct one velocity in $L^1_tW^{1,p}_x$ for all $p<\infty$, such that for every diffusivity in $(0,1]$ there is a weak solution close to $\bar B$ in norms that are integrated in time, uniformly in the diffusivity. So a prescribed large-scale evolution is possible for one velocity and all diffusivities. They do not claim that the velocity is continuous, that its trajectories are unique or return, or that the energy is bounded at every time. Rowan~\cite[Theorem~1.5]{Row25} constructs one smooth velocity for which the exponential growth rate of the magnetic energy, defined as an upper limit as $t\to\infty$, is at least a fixed positive number along a sequence of diffusivities tending to zero.

Flandoli, Maurelli and Neklyudov~\cite[Section~2.3]{FMN14} give a H\"older continuous velocity with unique trajectories that stretches a magnetic field infinitely on an axis. Zweibel~\cite[(21)--(25)]{Zwe02} computes the field in a flow that is periodic in time and returns every particle. Diffusion then changes the field, with an additional effective diffusivity that, for a fixed flow, tends to zero with the diffusivity. Jafari~\cite[Section~II.4]{Jaf26} notes that the statement that the end points of the perturbed paths do not collapse gives, by itself, neither convergence of the magnetic flux nor control of the deformation of surfaces. In the two-dimensional example of Drivas, Elgindi, Iyer and Jeong~\cite[Remark~1.2]{DEIJ22} the time integral of the energy grows at least like the inverse of the diffusivity. The paper~\cite{Ozo26} treats the opposite question. It gives a flow with unique trajectories that returns every particle, with bounded magnetic energy, for which the magnetic heat does not tend to zero.

For the equation with $\eta=0$, Bonicatto and Del Nin~\cite[Theorem~5.1]{BD25} prove uniqueness of the transported field, in the class of normal currents, if the velocity is Lipschitz in space and integrable in time. For signed solutions of the scalar continuity equation, uniqueness of the particle paths is not enough: Bonicatto and Gusev~\cite{BG19} show this for a bounded Borel velocity. Colombo and Sorella~\cite[Theorem~1.5]{CS26} construct continuous velocities with Sobolev regularity and signed solutions that are not transported along trajectories.

\section{Analytic tools}\label{sec:tools}

The results of this section are standard. We give short proofs because we need the form of the constants.

\subsection*{Notation}
Functions on $\T^d=\R^d/\Z^d$ are the same as periodic functions on $\R^d$. For a smooth function $\phi$ on $\T^d$ with values in $\R^k$ let $|\phi|_r$ be the sum of the suprema of all partial derivatives of order at most $r$ of all components. So $|\phi|_0$ is a sup norm. By $\|\cdot\|$ we denote the norm of $L^2(\T^3)$, for vectors and matrices with the Euclidean norm. Angle brackets with an index, such as $\av\phi_\sigma$, denote the mean over the variable in the index. ``Solenoidal'' means divergence-free in the sense of distributions. The letter $C$ stands for constants that may change from line to line.

\begin{lemma}[Linear systems]\label{lem:lin}
Let $v_1,\dots,v_l\in\R^d$ be constant vectors, and consider
\begin{equation}\label{eq:lin}
\partial_t\phi=\sum_i(v_i\cdot\nabla)^2\phi+(a\cdot\nabla)\phi+\cM\phi+\src,\qquad\phi(0)=\phi_0,
\end{equation}
on $[0,1]\times\T^d$, where $\phi$ has values in $\R^k$. Let $a$, $\cM$, $\src$ and all their space derivatives be continuous, and let $\phi_0$ be smooth. Then there is exactly one solution for which $\phi$, $\partial_t\phi$ and all space derivatives of $\phi$ are continuous. It satisfies the following bounds for $0\le t\le1$, with constants that depend only on the indicated quantities, on $d$ and on $k$.
\begin{enumerate}
\item[(a)] If $\cM=0$, then $|\phi_i(t)|_0\le|\phi_{0,i}|_0+\int_0^t|\src_i|_0\,ds$ for every component $i$.
\item[(b)] $|\phi(t)|_r\le\exp\bigl(C_r\int_0^1(|a|_r+|\cM|_r)\,ds\bigr)\bigl(|\phi_0|_r+\int_0^t|\src|_r\,ds\bigr)$.
\item[(c)] If $\int_0^1(|\nabla a|_0+|\cM|_0)\,ds\le\Gamma$ and $\int_0^1(|a|_r+|\cM|_r)\,ds\le\Lambda$ with $\Lambda\ge1$, then $|\phi(t)|_r\le C_{r,\Gamma}\,\Lambda^r\bigl(|\phi_0|_r+\int_0^t|\src|_r\,ds\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the existence we use Fourier--Galerkin approximations. In the energy estimate for $\partial^\beta\phi$ in $L^2$ the terms with $v_i$ are nonpositive, $\int\partial^\beta\phi\cdot(a\cdot\nabla)\partial^\beta\phi=-\frac12\int(\div a)|\partial^\beta\phi|^2$, and all other terms contain at most $|\beta|$ derivatives of $\phi$. So the approximations are bounded in all Sobolev spaces, and a subsequence converges with all space derivatives. The estimate with $\beta=0$ gives uniqueness.

For (a) let $\epsilon>0$ and $\Omega(t)=|\phi_{0,i}|_0+\epsilon+\int_0^t(|\src_i|_0+\epsilon)\,ds$. If $\phi_i=\Omega$ for the first time at a point $(t,x)$, then there $\nabla\phi_i=0$, $(v\cdot\nabla)^2\phi_i\le0$ for all $v$, and $\partial_t\phi_i\ge\Omega'>\src_i$, which contradicts~\eqref{eq:lin}. The same holds for $-\phi_i$, and $\epsilon\to0$ gives~(a).

Now apply $\partial^\beta$ with $|\beta|\le r$ to~\eqref{eq:lin} and use~(a) for $\partial^\beta\phi_i$, with the drift $a$ and everything else in the source. In the commutator of $\partial^\beta$ with $a\cdot\nabla$ at least one derivative falls on $a$, so it contains at most $r$ derivatives of $\phi$. Summation and Gronwall's inequality give~(b). For (c) we use induction on $r$. The terms with $r$ derivatives of $\phi$ have coefficients bounded by $C_r(|\nabla a|_0+|\cM|_0)$. The others are bounded by $C_r(|a|_r+|\cM|_r)|\phi|_{r-1}$, and we use the bound for $r-1$. Gronwall's inequality gives a factor that depends only on $r$ and $\Gamma$.
\end{proof}

\begin{lemma}[Shears]\label{lem:shear}
Let $v$ be a smooth function on $\T^3$ that does not depend on the coordinate $x_i$, let $g\ge0$ be continuous with $\int_0^1g\le1$, and let $u=g(t)\,v\,e_i$. Let $b$ be a smooth solution of
\[
\partial_tb=\sum_j(v_j\cdot\nabla)^2b+(b\cdot\nabla)u-(u\cdot\nabla)b+\src\qquad\text{on }[0,1]\times\T^3,
\]
with constant vectors $v_j$, possibly all zero. Then $|b(t)|_r\le C_r(1+|v|_{r+1})^{2r+1}\bigl(|b(0)|_r+\int_0^t|\src|_r\,ds\bigr)$.
\end{lemma}

\begin{proof}
First consider a scalar equation $\partial_t\phi=\sum_j(v_j\cdot\nabla)^2\phi-gv\,\partial_i\phi+\src$. Apply $\partial^\beta\partial_i^l$, where $\partial^\beta$ contains only derivatives in the other two directions. Each commutator term is a product of $g$, at least one derivative of $v$, and $\partial^{\beta'}\partial_i^{l+1}\phi$ with $|\beta'|<|\beta|$. Its total order is not larger than before, and it contains fewer derivatives in the other directions. So induction on $|\beta|$ and Lemma~\ref{lem:lin}(a) give $|\phi(t)|_r\le C_r(1+|v|_r)^r(|\phi(0)|_r+\int_0^t|\src|_r)$. This applies to the components $b_k$ with $k\ne i$. The component $b_i$ solves the same kind of equation with the additional source $g\sum_{k\ne i}b_k\partial_kv$.
\end{proof}

The point of Lemma~\ref{lem:shear} is that the bound is polynomial in $v$. We also need the following algebra. Let $\cD=(\cD_1,\cD_2,\cD_3)$ consist of three operators $\cD_i=v_i\cdot\nabla$ on some $\T^d$ with constant vectors $v_i\in\R^d$, for instance the partial derivatives on $\T^3$, and let $\curl_\cD F=(\cD_2F_3-\cD_3F_2,\,\cD_3F_1-\cD_1F_3,\,\cD_1F_2-\cD_2F_1)$. If $\cD\cdot U=\cD\cdot b=0$, then
\begin{equation}\label{eq:curl}
\curl_\cD(U\times b)=(b\cdot\cD)U-(U\cdot\cD)b .
\end{equation}
If $\cD\cdot U=0$ and $\partial_tb=(b\cdot\cD)U-(U\cdot\cD)b+c\,\cD^2b$, where $\cD^2=\sum_i\cD_i^2$, then the terms with first derivatives of both $U$ and $b$ cancel in $\cD\cdot\partial_tb$. So $\cD\cdot b$ solves a scalar equation $\partial_t\phi=-(U\cdot\cD)\phi+c\,\cD^2\phi$, and $\cD\cdot b=0$ is preserved.

\begin{lemma}[Energy estimate]\label{lem:energy}
Let $\eta>0$, $b\in C([0,1];L^2(\T^3;\R^3))$ and $\Psi\in L^2([0,1]\times\T^3;\R^3)$, and let $\partial_tb=\eta\Delta b+\curl\Psi$ in the sense of distributions. Then
\begin{equation}\label{eq:energy}
\|b(t)\|^2+\eta\int_0^t\|\nabla b\|^2\,ds\le\|b(0)\|^2+\frac1\eta\int_0^t\|\Psi\|^2\,ds\qquad(0\le t\le1).
\end{equation}
If $\Psi=u\times b+\Psi_1$ with $|u|\le U$, then
\begin{equation}\label{eq:stab}
\sup_{0\le t\le1}\|b(t)\|^2+\eta\int_0^1\|\nabla b\|^2\,dt\le2e^{2U^2/\eta}\Bigl(\|b(0)\|^2+\frac2\eta\int_0^1\|\Psi_1\|^2\,dt\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
For $\mathbf k\in\Z^3$ the Fourier coefficients satisfy $\hat b_{\mathbf k}'=2\pi i\,\mathbf k\times\hat\Psi_{\mathbf k}-4\pi^2\eta|\mathbf k|^2\hat b_{\mathbf k}$ for almost every $t$. Hence
\[
\frac{d}{dt}|\hat b_{\mathbf k}|^2\le4\pi|\mathbf k||\hat\Psi_{\mathbf k}||\hat b_{\mathbf k}|-8\pi^2\eta|\mathbf k|^2|\hat b_{\mathbf k}|^2\le\frac1\eta|\hat\Psi_{\mathbf k}|^2-4\pi^2\eta|\mathbf k|^2|\hat b_{\mathbf k}|^2 .
\]
We integrate and sum over $\mathbf k$ to get~\eqref{eq:energy}. In the second case $\|\Psi\|^2\le2U^2\|b\|^2+2\|\Psi_1\|^2$, and Gronwall's inequality bounds the left side of~\eqref{eq:energy} by half of the right side of~\eqref{eq:stab}.
\end{proof}

\begin{lemma}[Energy solutions]\label{lem:wp}
Let $\eta>0$, let $u\colon[0,1]\times\T^3\to\R^3$ be continuous with $\div u=0$, and let $B_0\in L^2$ be solenoidal. Then~\eqref{eq:ind} has exactly one energy solution $B$, and $\|\curl B(t)\|=\|\nabla B(t)\|$ for almost every $t$. If $u_n\to u$ uniformly and $B_{0,n}\to B_0$ in $L^2$, where $u_n$ and $B_{0,n}$ are of the same kind, then the energy solutions $B_n$ satisfy $\sup_t\|B_n(t)-B(t)\|\to0$ and $\int_0^1\|\nabla B_n-\nabla B\|^2dt\to0$.
\end{lemma}

\begin{proof}
The difference of two energy solutions satisfies~\eqref{eq:stab} with $\Psi_1=0$ and $b(0)=0$, so it is zero. If $B_n$ and $B_l$ are energy solutions for $u_n$ and $u_l$, then $b=B_n-B_l$ satisfies~\eqref{eq:stab} with $u=u_n$ and $\Psi_1=(u_n-u_l)\times B_l$. This gives the convergence, once we know that $B$ exists. For the existence take $u_n$ and $B_{0,n}$ smooth in space, by convolution in $x$. By Lemma~\ref{lem:lin} and the remarks after~\eqref{eq:curl} there are smooth solutions $B_n$. By the estimate just described they form a Cauchy sequence in the two norms, and we can pass to the limit in~\eqref{eq:weak}. Finally, $|\mathbf k\times\hat B_{\mathbf k}|=|\mathbf k||\hat B_{\mathbf k}|$ because $\mathbf k\cdot\hat B_{\mathbf k}=0$.
\end{proof}

So the heat is $\eta\int_0^1\|\nabla B\|^2dt$. We call its square root the \emph{root heat}. It is a seminorm.

\section{The tree of shears}\label{sec:tree}

\subsection{Parameters}\label{sec:par}
The numbers $Q_j$, $R_j$ and $\ell_j$ for $j\ge1$ and the number $A_1$ are fixed once and for all. The others are chosen in stages $n=1,2,\dots$, in the order of Table~\ref{tab:par}. At stage $n$ the number $A_n$ is already known.

\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}
\hline
Parameter & Value & Role\\
\hline
$Q_j$ & $Q_1=1$, $Q_j=2^{40j}$ for $j\ge2$ & number of strips in a run of depth $j$\\
$R_j$ & $1000^{\,j-1}$ & bound for derivatives of fluxes\\
$\ell_j$ & $\ell_1=1$, $\ell_{j+1}=\ell_j/(12Q_j)$ & length of a run of depth $j$\\
$A_j$ & $A_1=1/3000$, $A_{j+1}=1/(1000K_j)$ & amplitude of the main shears\\
$U_j$ & $18\,Q_jA_j/\ell_j$ & maximal speed of the main shears\\
\hline
\multicolumn{3}{l}{Chosen at stage $n$, in this order:}\\
$f^n$ & small perturbation of $f^{n-1}$ & initial density (Lemma~\ref{lem:generic})\\
$s,\chi$ & functions of $\sigma\in\T$ & masks (Section~\ref{sec:controls})\\
$a_{l,i},\ \tau$ & small numbers & probes (Lemma~\ref{lem:controls})\\
$\delta$ & small number; $\gamma=\delta^2$, $\lambda=-\delta/(2\pi)$ & strength of the pulses (Section~\ref{sec:insertion})\\
$\nu$ & large integer & determines all numbers below\\
$m,K_n,L,N$ & $m=\nu^2$, $K_n=m^6$, $L=2^\nu$, $N=mL$ & frequencies\\
$\eps,\eta_n$ & $\eps=1/L$, $\eta_n=m\,\eps^2$ & resistance at stage $n$\\
\hline
\end{tabular}
\medskip
\caption{The parameters and the order in which they are chosen. The quantities $s,\dots,\eps$ also depend on $n$, which we do not indicate.}\label{tab:par}
\end{table}

We shall ensure for all $j$ that
\begin{equation}\label{eq:hier}
K_jA_j\ge1,\qquad200\,Q_jA_j\le1,\qquad U_j\le2^{-j}/100\ \text{ if }j\ge2 .
\end{equation}
For $j=1$ the second inequality holds, and $U_1=0.006$. For $j\ge2$ the second and the third inequality are upper bounds for $A_j$, so they are lower bounds for $K_{j-1}$, and they hold if $\nu$ is large at stage $j-1$. By the first inequality, $A_{j+1}\le A_j/1000$.

\subsection{Runs, windows and slots}
A \emph{slot} is a time interval $[t_0,t_0+T]$. To \emph{perform} a solenoidal vector field $V$ in this slot means to use the velocity $T^{-1}g((t-t_0)/T)\,V$ with
\[
g(t)=6t(1-t),\qquad\bar g(t)=\int_0^tg=3t^2-2t^3 .
\]
We have $0\le g\le\frac32$, $g(0)=g(1)=0$ and $\bar g(1)=1$. So all velocities below are continuous in time. In the normalized time $(t-t_0)/T$ the velocity is $g\,V$ and the resistance is $T\eta$. The particle map of the slot is the time-one flow of $V$, and performing $-V$ in a later slot undoes it. If $V=v\,e_i$ and $v$ does not depend on $x_i$, then the particle map is the \emph{shear} $x\mapsto x+v(x)e_i$, and we also say that the shear is performed. A slot with velocity zero is called \emph{idle}, or a \emph{wait}.

A \emph{run} of depth $j$ is a time interval of length $\ell_j$ together with a horizontal direction, a smooth function $G$ on $\T^2$ called its \emph{flux}, a closed set $E\subseteq\T^2$ that contains the support of $G$, and a smooth \emph{cutoff} $\kappa$ with values in $[0,1]$. The direction is $x$ if $j$ is odd and $y$ if $j$ is even. We describe everything for the direction $x$. For the direction $y$ one exchanges the two horizontal coordinates and the corresponding components of vectors. The cutoff is a function of the transverse coordinate $y$, and it is equal to one in a neighborhood of the projection of $E$ to the $y$-axis. The run of depth $1$ is the interval $[0,1]$ with
\[
G=F,\qquad F(x,y)=\frac{\sin(2\pi x)}{3000},\qquad E=\T^2,\qquad\kappa=1 .
\]
If $E$ is empty, then the run is idle. Otherwise let $d$ be the distance on the circle $\R/\Z$, and let $\omega_0,\dots,\omega_{Q_j-1}$ be a smooth partition of unity on this circle such that $\omega_q$ vanishes where $d(x,q/Q_j)\ge1/Q_j$, at most two of the functions are nonzero at each point, and $|\omega_q'|\le2Q_j$. For $Q_1=1$ we take $\omega_0=1$. For $q=0,\dots,Q_j-1$ in this order, and for each $q$ for $w=0,1,2$ in this order, the run has a \emph{window} of four slots of length $\ell_{j+1}$. This fills the run, since $12Q_j\ell_{j+1}=\ell_j$. Let
\[
\phi_w=2\pi K_jy+\tfrac{2\pi w}3,\qquad v_w(y)=A_j\sin\phi_w,\qquad\beta_w(y)=\frac{\cos\phi_w}{3\pi K_jA_j} .
\]
\begin{enumerate}
\item[1.] In the first slot the \emph{main shear} $S_w(x,y)=(x+\kappa(y)v_w(y),\,y)$ is performed.
\item[2.] The second slot is the \emph{insertion slot}. It contains a closed motion, which will be described in Section~\ref{sec:insertion}.
\item[3.] The third slot is the \emph{child slot}. It is a run of depth $j+1$ and direction $y$ with the flux
\begin{equation}\label{eq:P}
P(x,y)=-(\omega_qG)(x-v_w(y),y)\,\beta_w(y),
\end{equation}
the set $\hat E=S_w\bigl(E\cap\{d(x,q/Q_j)\le1/Q_j\}\bigr)$ and a cutoff $\hat\kappa(x)$ that is one for $d(x,q/Q_j)\le2/Q_j$, zero for $d(x,q/Q_j)\ge3/Q_j$ and satisfies $|\hat\kappa'|\le2Q_j$. For $Q_1=1$ we take $\hat\kappa=1$.
\item[4.] In the fourth slot the main shear is undone.
\end{enumerate}
The child is a run as described above. Indeed, if $P(x,y)\ne0$, then $(x-v_w(y),y)\in E$, so $\kappa(y)=1$ and $(x,y)\in\hat E$. Since $A_j<1/Q_j$, the cutoff $\hat\kappa$ is one near the projection of $\hat E$. The maximal speed of a main shear is $\frac32A_j/\ell_{j+1}=U_j$.

\emph{Stage $n$} means that the slots of all runs of depth at most $n$ are filled as described, and the child slots of the runs of depth $n$ are idle. We denote the velocity at stage $n$ by $u^n$. At the next stage only these idle slots are changed.

\subsection{Formal evolution}\label{sec:formal}
A horizontal shear $S$ that does not depend on $z$ transports a field $p(x,y)e_z$ to $(p\circ S^{-1})e_z$ if $\eta=0$. This motivates the following definition. The \emph{formal evolution} of a density $p(x,y)$ at stage $n$ is this transport in the first and the fourth slots. In the insertion slots of depth less than $n$ and in idle slots the density does not change. In an insertion slot of depth $n$ the function $\partial_yP$ is added to it. (If the direction of the run is $y$, then it is $\partial_xP$.) The construction in Sections~\ref{sec:last}--\ref{sec:stage} will make the actual fields follow this formal evolution.

\begin{lemma}\label{lem:tree}
Consider stage $n$.
\begin{enumerate}
\item[(a)] In the formal evolution every run of depth $j\le n$, direction $x$ and flux $G$ adds $\partial_xG$ to every density that enters it. In particular the whole evolution from time $0$ to $1$ adds $\partial_xF=\frac{2\pi}{3000}\cos(2\pi x)$.
\item[(b)] The flux of a run of depth $j$ satisfies $|G|\le A_jR_j$, $|\partial_xG|\le R_j$ and $|\partial_yG|\le R_j$.
\item[(c)] Every function $\partial_yP$ added at depth $n$ has norm at most $1000$ in $L^2$. If the initial density has norm less than $2$, then the density has norm less than $5100$ at all times.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $G_q=\omega_qG$. We differentiate~\eqref{eq:P} and compose with $S_w$. Where $\kappa(y)\ne1$, the function $G_q$ vanishes near the whole line with this $y$. So everywhere
\[
(\partial_yP)\circ S_w=-\partial_yG_q\,\beta_w-G_q\,\beta_w'+\partial_xG_q\,v_w'\beta_w,\qquad v_w'\beta_w=\tfrac23\cos^2\phi_w .
\]
For the three phases we have $\sum_w\beta_w=\sum_w\beta_w'=0$ and $\sum_w\cos^2\phi_w=\frac32$. Hence
\begin{equation}\label{eq:three}
\sum_{w=0}^2(\partial_yP)\circ S_w=\partial_x(\omega_qG) .
\end{equation}
Suppose that the second and third slots together add $\partial_yP$. Then the window changes $p$ to $(p\circ S_w^{-1}+\partial_yP)\circ S_w=p+(\partial_yP)\circ S_w$. By~\eqref{eq:three} the three windows for one $q$ add $\partial_x(\omega_qG)$, and the whole run adds $\partial_xG$. At depth $n$ the assumption holds by definition. For $j<n$ it holds because the child adds $\partial_yP$, by induction.

(b) For the first run the bounds hold, since $2\pi/3000<1$. Suppose they hold for $G$. Since $|\partial_xG_q|\le R_j+2Q_jA_jR_j$, $|\partial_yG_q|\le R_j$, $|G_q|\le A_jR_j$ and $|\beta_w'|\le2/(3A_j)$,
\begin{align*}
|P|&\le\frac{R_j}{3\pi K_j}\le\frac{R_j}{K_j}=A_{j+1}R_{j+1},\qquad|\partial_xP|\le\frac{R_j+2Q_jA_jR_j}{3\pi K_jA_j},\\
|\partial_yP|&\le\frac{R_j}{3\pi K_jA_j}+\frac23R_j+\frac23(R_j+2Q_jA_jR_j).
\end{align*}
By~\eqref{eq:hier} the last two bounds are less than $2R_j\le R_{j+1}$.

(c) If $j\ge2$, then the set $E$ of a run of depth $j$ lies in a strip of width at most $2/Q_{j-1}+2A_{j-1}\le4/Q_{j-1}$, and its area is at most $\min(1,4/Q_{j-1})$. Hence a function added at depth $n$ has norm at most $R_{n+1}\min(1,2Q_n^{-1/2})$. This is $1000$ for $n=1$. For $n\ge2$ it is at most $1000^n\cdot2\cdot2^{-20n}<1$.

Fix a time. The density is the transported initial density plus the additions that have been made. Transport by shears does not change $L^2$ norms. We group the additions by the runs that are active at this time, one for each depth $j$ up to some depth. In the active run of depth $j$ the finished triples of windows have added $\partial_x(\sum_{i<q}\omega_iG)$. At each point $\sum_{i<q}\omega_i$ is $0$ or $1$ or one of the functions $\omega_i$ or $1-\omega_i$. So this sum is bounded by $R_j+2Q_jA_jR_j\le2R_j$, and it is supported in $E$. In addition at most three windows of the current triple have made their addition $\partial_yP$, possibly still in the displaced position. A child that is not finished is counted at depth $j+1$. For $j=1$ there are no finished triples before the end, because $Q_1=1$. So the norm of all additions is at most
\[
3R_2+\sum_{j\ge2}\bigl(2R_j\min(1,2Q_{j-1}^{-1/2})+3R_{j+1}\cdot2Q_j^{-1/2}\bigr) .
\]
The first two terms are $3000$ and, for $j=2$, $2R_2=2000$. Since $1000<2^{10}$, the other terms are at most $4\cdot2^{-10(j-1)}$ for $j\ge3$ and $6\cdot2^{-10j}$ for $j\ge2$, and their sum is less than $1$. At the end of the first run the addition is $\partial_xF$, which is smaller. This proves~(c).
\end{proof}

\section{The last level}\label{sec:last}

In Sections~\ref{sec:last}--\ref{sec:stage} we fix a stage $n$ and everything that was chosen at earlier stages, in particular $A_n$. We may assume that the runs of depth $n$ have direction $x$. Otherwise we exchange $x$ and $y$, which does not change the form of the equation $\partial_tB=(B\cdot\nabla)u-(u\cdot\nabla)B+\eta\Delta B$. We write $K=K_n$ and $k=1/K$, and we study what happens as $K\to\infty$. Let $\theta\in\T$ be an independent variable. For a function $q(x,y,\theta)$ on $\T^3$ we call $q(x,y,Ky)$ its \emph{evaluation}. The chain rule gives
\begin{equation}\label{eq:D}
\partial_y\bigl[q(x,y,Ky)\bigr]=K\,(Dq)(x,y,Ky),\qquad D=\partial_\theta+k\,\partial_y .
\end{equation}

An insertion slot of depth $n$ has three parts. In its first quarter we perform an \emph{extra shear} by $\frac18(1-\kappa(y))\,v_w(y)$ in the direction $x$, in its last quarter we undo it, and the middle half will contain the small motions. The speed of the extra shear is at most $\frac32\cdot\frac18A_n/(\frac14\ell_{n+1})\le U_n$. Inside the slot we let the formal evolution be as follows: the extra shear and its inverse transport the density, and $\partial_yP$ is added in the middle half. Since the extra shear is zero near the transverse support of $P$ and preserves area, this agrees at the end of the slot with Section~\ref{sec:formal}, and Lemma~\ref{lem:tree} remains true. The purpose of the extra shear is that in every insertion slot the density is now shifted by
\begin{equation}\label{eq:shift}
\tilde A(y)\sin\phi_w,\qquad\tilde A=\kappa A_n+\tfrac18(1-\kappa)A_n>0 .
\end{equation}

\begin{lemma}\label{lem:profiles}
Consider an insertion slot of depth $n$ and let $f$ be the initial density. There are smooth functions $p_*$, $p_1$ and $H$ on $\T^3$ that do not depend on $K$ such that the density in the formal evolution just after the extra shear is the evaluation of $p^k=p_*+k\,p_1$, and the function $\partial_yP$ to be added is the evaluation of $DH$. The functions $p_1$ and $H$ do not depend on $f$, and
\begin{equation}\label{eq:pstar}
p_*(x,y,\theta)=f\bigl(\cT(x-\tilde A(y)\sin(2\pi\theta+\tfrac{2\pi w}3),\,y)\bigr)+(\text{a function that does not depend on }f),
\end{equation}
where $\cT$ is a smooth area-preserving diffeomorphism of $\T^2$ that does not depend on $K$.
\end{lemma}

\begin{proof}
By~\eqref{eq:P}, $P$ is $k$ times the evaluation of
\[
H(x,y,\theta)=-(\omega_qG)(x-A_n\sin\phi,y)\,\frac{\cos\phi}{3\pi A_n},\qquad\phi=2\pi\theta+\tfrac{2\pi w}3 ,
\]
and $\partial_yP$ is the evaluation of $DH$ by~\eqref{eq:D}. At the start of each run of depth $n$ the density does not depend on $K$. Indeed, by Lemma~\ref{lem:tree}(a) the finished runs have added derivatives of their fluxes, and these fluxes and the unfinished shears of smaller depth do not depend on $K$. On the initial density all finished shears cancel, and the unfinished ones of smaller depth compose to $\cT$. Within the run each finished window has added $(\partial_yP)\circ S_w$. This is the evaluation of $(DH)(x+\kappa(y)A_n\sin\phi,y,\theta)$ with the $H$ and $\phi$ of that window, which is an affine function of $k$. Finally the density is shifted by~\eqref{eq:shift}, which also preserves the form $p_*+kp_1$.
\end{proof}

\begin{lemma}\label{lem:generic}
Let $f$ be smooth with mean zero, $r\ge0$ and $\epsilon>0$. There is a smooth $\tilde f$ with mean zero and $|\tilde f-f|_r<\epsilon$ such that, for the initial density $\tilde f$, in every insertion slot of depth $n$
\begin{equation}\label{eq:jet}
\sum_{i=0}^6|\partial_\theta^ip_*|>0\qquad\text{on }\T^3 .
\end{equation}
\end{lemma}

\begin{proof}
Let $g_1,\dots,g_4$ be the functions $\sin2\pi X,\cos2\pi X,\sin4\pi X,\cos4\pi X$ of $X\in\T$. They are linearly independent solutions of a linear differential equation of order four, so their Wronskian has no zeros. Number the insertion slots by $\iota=1,\dots,I$, with maps $\cT_\iota$ as in Lemma~\ref{lem:profiles}, and for $c\in\R^{4I}$ let
\[
f_c=f+\sum_{\iota,i}c_{\iota,i}\;g_i\circ\mathrm{pr}_1\circ\cT_\iota^{-1},
\]
where $\mathrm{pr}_1$ is the projection to the first coordinate. These functions have mean zero, since $\cT_\iota$ preserves area. Fix a slot $\iota$ and all $c_{\iota',i}$ with $\iota'\ne\iota$. By~\eqref{eq:pstar} the function $p_*$ of this slot is $p_0+\sum_ic_{\iota,i}\,g_i(X)$, where $p_0$ does not depend on $c_{\iota,1},\dots,c_{\iota,4}$ and $X(x,y,\theta)=x-\tilde A(y)\sin(2\pi\theta+\frac{2\pi w}3)$.

Consider the matrix of the derivatives $\partial_\theta^lg_i(X)$. Where $\partial_\theta X\ne0$, we take $l=0,1,2,3$. By the chain rule this matrix is the Wronskian matrix of $g_1,\dots,g_4$ at $X$ multiplied from the left by a triangular matrix with the diagonal entries $(\partial_\theta X)^l$. So it is invertible. Where $\partial_\theta X=0$, we have $\partial_\theta^2X\neq0$ because $\tilde A>0$, and for fixed $x$ and $y$ the function $X$ is even about this value of $\theta$. We take $l=0,2,4,6$. By Taylor's formula the matrix is again the Wronskian matrix multiplied by a triangular matrix, now with the diagonal entries $(2i)!\,(\partial_\theta^2X/2)^i/i!$ for $i=0,\dots,3$. So it is invertible at these points, and therefore also near them.

Hence $\T^3$ is the union of two open sets on each of which four of the equations $\partial_\theta^lp_*=0$ with $l\le6$ determine $(c_{\iota,1},\dots,c_{\iota,4})$ as a smooth function of the point. The image of an open set of dimension three under a smooth map to $\R^4$ has measure zero. So the set of $c_\iota$ for which~\eqref{eq:jet} fails somewhere has measure zero. By compactness the set of $c\in\R^{4I}$ for which~\eqref{eq:jet} fails in slot $\iota$ is closed, and by Fubini's theorem it has measure zero. So there are arbitrarily small $c$ for which~\eqref{eq:jet} holds in all slots.
\end{proof}

\section{Algebra of the small motions}\label{sec:controls}

In this section there are no differential equations. We show how a function $\chi\,DJ$ with $\chi$ close to one can be added to $p$ by operations of two simple types. In the next sections these operations will be realized by small motions.

Let $\sigma\in\T$ be a further independent variable. A pair of \emph{masks} consists of smooth functions $s,\chi$ on $\T$ such that $s$ is odd, $|s|\le1$, $\chi$ is even, $0\le\chi\le2$, $\int\chi=1$, and $s^2=1$ on a neighborhood of the support of $\chi$. For every $\epsilon>0$ there are masks with $\int(\chi-1)^2<\epsilon$: let $s$ be a smooth odd function with $|s|\le1$ that is $1$ on $[\epsilon',\frac12-\epsilon']$ and $-1$ on $[\frac12+\epsilon',1-\epsilon']$ with a small $\epsilon'$, and let $\chi$ be an even smooth function with values in $[0,1]$ that is supported in the interior of these intervals and is equal to one on most of them, divided by its mean. Let
\[
\psi(\sigma)=\int_0^\sigma s .
\]
Since $s$ is odd, $\psi$ is periodic and even.

We consider pairs of functions $(p,h)$ of $(x,y,\theta,\sigma)\in\T^4$ and the operations
\begin{equation}\label{eq:ops}
\OH(c)\colon\ h\mapsto h+c\,p,\qquad\OV(\alpha)\colon\ p\mapsto p+\alpha\,s\,Dh,
\end{equation}
where $c$ is a smooth function on $\T^4$ and $\alpha\in\R$. The \emph{flux} of $\OV(\alpha)$ is the function $\alpha\,s\,h$, and its \emph{mean flux} is $\alpha\av{sh}_\sigma$. So $\OV(\alpha)$ adds $D$ of the flux to $p$, since $s$ does not depend on $y$ and $\theta$. The operator $D$ contains no derivative in $\sigma$, so we can follow the operations for each $\sigma$ separately.

Let $p_*,p_1,H$ be smooth functions of $(x,y,\theta)$ with~\eqref{eq:jet}, let $p^k=p_*+kp_1$, and let $(s,\chi)$ be masks. The controls $c$ will depend on $k$ and on a \emph{target} $J(x,y,\theta)$ close to $H$. We call such a family $c_{k,J}$ \emph{tame} if for every $r$ there is an $r'$ such that for every $\Gamma$ there is a $C$ with the following property: for all $k$ and for all targets $J,\tilde J$ with $|J|_{r'},|\tilde J|_{r'}\le\Gamma$ and $J_\rho=J+\rho(\tilde J-J)$, $0\le\rho\le1$, we have
\[
|c_{k,J}|_r\le C,\qquad\bigl|\partial_\rho c_{k,J_\rho}\bigr|_r\le C\,|\tilde J-J|_{r'} .
\]
So the number $r'$ of derivatives that are needed does not depend on $\Gamma$. Sums, products and derivatives of tame families are tame, and so are quotients if the denominators are bounded away from zero.

\begin{lemma}\label{lem:controls}
There are $k_0>0$ and a finite list of operations~\eqref{eq:ops} with the following properties. The length of the list, the types of the operations and the numbers $\alpha$ are fixed. The functions $c=c_{k,J}$ are defined for $0\le k\le k_0$ and smooth targets $J$ with $|J-H|_{12}<1$, and they form tame families. For all such $k$ and $J$, if the list is applied to $(p^k,0)$, then:
\begin{enumerate}
\item[(i)] every function $c$ is odd in $\sigma$, the numbers $\alpha$ add up to zero, and the last operation is $\OV(1)$;
\item[(ii)] before the last operation the pair is $(p^k,\,s\chi J)$, and after it $(p^k+\chi DJ,\,s\chi J)$;
\item[(iii)] before the last operation the first function differs from $p^k$ by at most $1$ at every point, also during each operation $\OV(\alpha)$ if this is replaced by $\OV(\vartheta\alpha)$ with $0\le\vartheta\le1$;
\item[(iv)] the mean fluxes of all operations $\OV(\alpha)$ add up to $J$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Probes.} Let $\tau>0$ and $a\in\R$. A \emph{probe} consists of the operations $\OH(s/\tau)$, $\OV(a\tau)$, repeated six times. In terms of $p$ and $\varrho=\tau sh$, one repetition is $\varrho\mapsto\varrho+s^2p$, $p\mapsto p+aD\varrho$. Where $s^2=1$ this is the action of
\[
\pM(t)=\begin{pmatrix}1+t&t\\1&1\end{pmatrix},\qquad t=aD,
\]
on the vector $(p,\varrho)$. We have $\det\pM=1$. Let $\pA$ and $\pB$ be the entries in the first row of $\pM(t)^6$. They are polynomials of degree at most six. The upper left entries of the powers of $\pM$ satisfy $\pA_{l+1}=(2+t)\pA_l-\pA_{l-1}$ with $\pA_0=1$ and $\pA_1=1+t$, which gives
\begin{equation}\label{eq:A}
\pA(t)=1+21t+70t^2+84t^3+45t^4+11t^5+t^6 ,
\end{equation}
and $\pB(0)=0$ because $\pM(0)$ is lower triangular. Since the determinant is one, $\pM(t)^{-6}$ maps $(0,1)$ to $(-\pB(t),\pA(t))$. The \emph{reversed probe} consists of the operations $\OV(-a\tau)$, $\OH(-s/\tau)$, repeated six times. It undoes the probe at every point, also where $s^2\ne1$.

\emph{Nodes.} By~\eqref{eq:jet}, and since all coefficients in~\eqref{eq:A} are nonzero, $\pA(a\,\partial_\theta)p_*$ is at each point of $\T^3$ a nonzero polynomial in $a$ of degree at most six. So for each point there are seven distinct numbers $a$ in a given interval $(0,a_0)$ for which it is not zero at this point, and then also nearby. By compactness there are finitely many open sets $O_l$ that cover $\T^3$, distinct nodes $a_{l,1},\dots,a_{l,7}\in(0,a_0)$ for each $l$, and a number $c_0>0$ with
\[
|\pA(a_{l,i}\,\partial_\theta)p_*|\ge2c_0\qquad\text{on }O_l\text{ for all }l,i .
\]
Let $\pi_l$ be smooth functions with compact support in $O_l$ and $\sum_l\pi_l=1$. By Lagrange interpolation, for all polynomials $q$ of degree at most six,
\begin{equation}\label{eq:lag}
\sum_{i=1}^7\rho_{l,i}\,q(a_{l,i})=q(0),\qquad\text{where}\quad\rho_{l,i}=\prod_{i'\ne i}\frac{-a_{l,i'}}{a_{l,i}-a_{l,i'}} .
\end{equation}

\emph{The list.} It begins with $\OV(-1)$. Then, for each pair $(l,i)$, there is an \emph{excursion}: the probe with $a=a_{l,i}$, the \emph{deposit} $\OH(c_{l,i})$ with
\[
c_{l,i}=\frac{s\,\chi\,\rho_{l,i}\,\pi_l\,J}{p_{\mathrm{cur}}},
\]
and the reversed probe. Here $p_{\mathrm{cur}}$ is the first function at this moment, and $c_{l,i}=0$ where $\chi\pi_l=0$. The list ends with $\OV(1)$.

The first operation changes nothing, since $h=0$. A deposit adds $s\chi\rho_{l,i}\pi_lJ$ to $h$ and, since $s^2\chi=\chi$, it adds $\tau\chi\rho_{l,i}\pi_lJ$ to $\varrho$. Where $s^2\ne1$ there is no deposit, and the excursion changes nothing. Where $s^2=1$ the excursion adds
\begin{equation}\label{eq:net}
\tau\chi\,\bigl(-\pB(a_{l,i}D),\ \pA(a_{l,i}D)\bigr)(\rho_{l,i}\pi_lJ)
\end{equation}
to $(p,\varrho)$. In both cases the change of $p$ and $\varrho$ is $O(\tau)$ in every norm $|\cdot|_r$. So before the deposit in the excursion $(l,i)$ we have $p_{\mathrm{cur}}=\pA(a_{l,i}D)p^k+O(\tau)$ where $s^2=1$, and the sup norm of the error involves at most $12$ derivatives of $J$. As $k\to0$, $\pA(a_{l,i}D)p^k\to\pA(a_{l,i}\partial_\theta)p_*$ uniformly. Hence, if $\tau$ and $k_0$ are small enough, then $|p_{\mathrm{cur}}|\ge c_0$ on a neighborhood of the support of $\chi\pi_l$, and all $c_{l,i}$ are smooth. They are built from $J$ and $p^k$ by finitely many sums, products, applications of $D$ and divisions by functions bounded away from zero, so they are tame.

Now sum~\eqref{eq:net} over $i$. By~\eqref{eq:lag}, applied to the coefficients of the powers of $D$, the first component vanishes because $\pB(0)=0$, and the second is $\tau\chi\pi_lJ$ because $\pA(0)=1$. After the sum over $l$ the pair $(p,\varrho)$ is $(p^k,\tau\chi J)$, and $h=s\chi J$. The last operation adds $sD(s\chi J)=\chi DJ$ to $p$. This proves~(ii). Each reversed probe cancels the numbers $\alpha$ of its probe, and $-1+1=0$. By induction along the list $p$ is even and $h$ is odd in $\sigma$, because $s$ is odd and $\chi$ is even. So all $c$ are odd. This proves~(i).

For (iii) note that a probe with $a=0$ does not change $p$. So a probe that starts at $(p^k,0)$ changes $p$ by at most $C|a|$, where $C$ depends only on $|p_*|_6+|p_1|_6$. This also holds during its operations and where $s^2\ne1$. We choose $a_0$ so small that this is less than $\frac12$ for $0<a<a_0$. The reversed probe goes back along the same functions. All other contributions come from the deposits and are $O(\tau)$, and we choose $\tau$ so small that they are less than $\frac12$. The order of the choices is $a_0$, the nodes and $\pi_l$, and then $\tau$ and $k_0$.

For (iv) consider an excursion. By linearity the functions during it are the sum of two parts. The first is the probe and its reversal without the deposit. In it each operation $\OV(a\tau)$ has a partner $\OV(-a\tau)$ that acts on the same $h$, so the fluxes cancel. The second part is the reversed probe applied to $(0,v)$ with $v=\tau\chi\rho_{l,i}\pi_lJ$. The flux of $\OV(-a\tau)$ is $-a\varrho$, and $\varrho$ is always a polynomial in $aD$ applied to $v$. So the total flux is $a\,q(aD)v$ for some polynomial $q$. The total change of $p$ is $D$ applied to the flux, that is, $aD\,q(aD)v$, and by~\eqref{eq:net} it is $-\pB(aD)v$. Both statements are identities between polynomials in $t=aD$. So $t\,q(t)=-\pB(t)$ and $q$ has degree at most five. Hence the total flux $a\,q(aD)v$ is a polynomial in $a$ of degree at most six without constant term, and by~\eqref{eq:lag} its sum over $i$ is zero. The first operation $\OV(-1)$ has flux zero. The last one has the mean flux $\av{s\cdot s\chi J}_\sigma=\av\chi_\sigma J=J$.
\end{proof}

\section{The insertion}\label{sec:insertion}

We return to stage $n$ and an insertion slot of depth $n$. Let $\nu$ be a large integer and, as in Table~\ref{tab:par},
\begin{equation}\label{eq:scales}
m=\nu^2,\quad K=m^6,\quad L=2^\nu,\quad\eps=\frac1L,\quad N=mL,\quad\eta=m\,\eps^2 .
\end{equation}
For all $r,a,c>0$ we have $m^r\eps\to0$ and $e^{-cm}\le\eps^a$ for large $\nu$. Let $\delta\in(0,1)$, $\gamma=\delta^2$ and $\lambda=-\delta/(2\pi)$. Let $J=J_\nu$ be targets with $|J_\nu-H|_r\to0$ for every $r$, to be chosen in Lemma~\ref{lem:calib}. Take the list of Lemma~\ref{lem:controls} with $k=1/K$. In the middle half of the insertion slot its operations are realized as follows, one after the other (see Figure~\ref{fig:insertion}).

\begin{figure}[!h]
\renewcommand{\arraystretch}{1.3}
{\small
\begin{tabular}{|c|c|c|c|}
\hline
\ main shear $S_w$\ \ &\ \ \textbf{insertion slot}\ \ &\ \ child slot (depth $n+1$)\ \ &\ \ $S_w^{-1}$\ \ \\
\hline
\end{tabular}

\medskip
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|}
\hline
extra&slide&$V$&wait&$-V$&wait&slide&$\,\cdots\,$&slide&long&(extra\\
shear&$\alpha=-1$&&&&&&&$\alpha=1$&wait&shear)$^{-1}$\\
\hline
\end{tabular}}
\caption{Above: the four slots of a window of depth $n$. Below: the inside of its insertion slot. The first and the last slide realize $\OV(-1)$ and $\OV(1)$. Time runs from left to right, not to scale.}\label{fig:insertion}
\end{figure}

\begin{itemize}
\item For $\OH(c)$ we perform the field $V$ in a slot of length $m^{-4}$, wait for the time $m^{-2}$, perform $-V$ in a slot of length $m^{-4}$ and wait for the time $m^{-2}$. Here $c$ is evaluated at $(x,y,Ky,Lx)$, and
\begin{equation}\label{eq:V}
V=\Bigl(\frac\delta N\sin2\pi Nz,\ \ \frac\lambda N\,c\,\cos2\pi Nz,\ \ -\frac\lambda{2\pi N^2}\,\partial_y[c]\,\sin2\pi Nz\Bigr),
\end{equation}
where $\partial_y[c]=K\,(Dc)(x,y,Ky,Lx)$ is the derivative of the evaluated function. We call $V$ and $-V$ \emph{pulses}.
\item For $\OV(\alpha)$ we perform the \emph{slide} $W(Lx)\,e_z$ with $W(\sigma)=\dfrac{\alpha m}{\gamma K}\,\psi(\sigma)$ in a slot of length $m^{-2}$.
\item The remaining time is a \emph{long wait}. For large $\nu$ it is at least $\frac14\ell_{n+1}$.
\end{itemize}

Since $S_w$ and the extra shear change only $x$, and $K,L,N$ are integers, everything is periodic.

\begin{lemma}\label{lem:motion}
Let the list and $\delta$ be fixed.
\begin{enumerate}
\item[(a)] The velocity in the insertion slot is smooth in space and solenoidal. Every particle path in $\R^3$ that enters the slot is at the end of the slot back at the point where it entered.
\item[(b)] The maximal speed in the middle half of the slot tends to zero as $\nu\to\infty$.
\item[(c)] There is a constant $C_1$ that depends on the list but not on $\delta$, such that $|\nabla V|\le C_1\delta$ for all pulses if $\nu$ is large. Suppose that $C_1\delta\le\frac12$ and that $\nu$ is large, and consider the solution of~\eqref{eq:ind} with $\eta=0$ that enters the slot as $p(x,y)e_z$. At the end of the slot it is $p(x,y)e_z$ again, and in the slot its norm is at most $2\|p\|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $\partial_xV_1=0$ and $\partial_yV_2+\partial_zV_3=\frac\lambda N\partial_y[c]\cos2\pi Nz-\frac\lambda N\partial_y[c]\cos2\pi Nz=0$. Slides are shears. Each pair $V,-V$ with a wait in between returns every particle. The slides move the particles only vertically, by amounts that depend only on $x$ and add up to zero by Lemma~\ref{lem:controls}(i). So the middle half returns every particle, and the extra shear at the beginning is undone at the end.

(b) The speeds are at most $\frac32m^4|V|\le C(m^4/N+m^4K/N^2)$ for the pulses and $\frac32m^2|W|\le Cm^3/(\gamma K)=C\gamma^{-1}m^{-3}$ for the slides.

(c) The derivatives of $c$ evaluated at $(x,y,Ky,Lx)$ are bounded by $CL$ with respect to $x$ and by $CK$ with respect to $y$. So the derivatives of~\eqref{eq:V} with respect to $z$ of the first two components are bounded by $C\delta$, and all others are at most $C\delta(L/N+K/N+KL/N^2+K^2/N^2)=o(1)\delta$. Here $C$ depends on bounds for the functions $c_{k,J}$ for $J$ near $H$, which do not involve $\delta$. If $\eta=0$, then the solution of~\eqref{eq:ind} for a smooth velocity is $B(t,\Xi_t(x))=D\Xi_t(x)B(0,x)$, where $\Xi_t$ is the particle map. In the extra shear a field $p(x,y)e_z$ keeps this form and its norm, in a slide it does not change at all, and in a wait nothing happens. In a pair of pulses $|D\Xi_t|\le e^{C_1\delta}\le2$, and after the pair $\Xi$ is the identity, so the field is restored. Since $\Xi_t$ preserves volume, the bound for the norm follows.
\end{proof}

\section{The fields in an insertion}\label{sec:lift}

The fields in the middle half of an insertion slot depend on $x,y,z$ and on the three rapid variables $Ky$, $Lx$ and $Nz$. We now make these three variables independent. We compare the evolution with a simpler one, in which $\eps=0$, and show that the errors do not become dangerous.

\subsection{Classes of functions}\label{sec:classes}
From now on, families of functions depend on $\nu\to\infty$. We write $\cP$ for the class of families $\phi$ of smooth functions on a torus such that for every $r$ there is a number $a$ with $|\phi|_r\le m^a$ for all large $\nu$, and $\eps^i\cP$ for the class of the families $\eps^i\phi$ with $\phi\in\cP$. A family is \emph{rapid} if for all $r$ and $a$ we have $|\phi|_r\le m^{-a}$ for large $\nu$. It is \emph{negligible} if for all $r$ and $a$ we have $|\phi|_r\le\eps^a$ for large $\nu$. So negligible families and families in $\eps\cP$ are rapid. The evaluation of a function of $(x,y,z,\theta,\sigma,\zeta)$ is the function
\[
\phi(x,y,z,Ky,Lx,Nz)
\]
on $\T^3$. Its norm $|\cdot|_r$ is at most $CN^r|\phi|_r$, and for functions that do not depend on $\sigma$ and $\zeta$ it is at most $CK^r|\phi|_r=Cm^{6r}|\phi|_r$.

\subsection{The lifted equations}
The gradient of the evaluation of $b$ is the evaluation of $\eps^{-1}\cD_\eps b$ with
\begin{equation}\label{eq:De}
\cD_\eps=\bigl(\partial_\sigma+\eps\partial_x,\ \ \eps KD,\ \ m\partial_\zeta+\eps\partial_z\bigr),\qquad D=\partial_\theta+k\,\partial_y .
\end{equation}
In the normalized time of a slot of length $T$ the operator $T\eta\Delta$ becomes $Tm\,\cD_\eps^2$. Since $1/N=\eps/m$, the field $V$ in~\eqref{eq:V} is the evaluation of $\eps\,\cU_\eps$ with
\begin{equation}\label{eq:U}
\cU_\eps=\Bigl(\frac\delta m\sin2\pi\zeta,\ \ \frac\lambda m\,c\,\cos2\pi\zeta,\ \ -\frac{\eps K\lambda}{2\pi m^2}\,(Dc)\,\sin2\pi\zeta\Bigr),
\end{equation}
and $\cD_\eps\cdot\cU_\eps=0$. So in normalized time the equation for a solenoidal field in a pulse $\pm V$ is the evaluation of
\begin{equation}\label{eq:pulse}
\partial_tb=\pm g\bigl((b\cdot\cD_\eps)\,\cU_\eps-(\cU_\eps\cdot\cD_\eps)b\bigr)+m^{-3}\cD_\eps^2b\qquad\text{on }\T^6 .
\end{equation}
By uniqueness in Lemma~\ref{lem:lin}, the evaluation of a solution of~\eqref{eq:pulse} is the solution of~\eqref{eq:ind} in the pulse. A short wait multiplies the lifted field by $\exp(m^{-1}\cD_\eps^2)$, and a long wait of length $T$ by $\exp(Tm\cD_\eps^2)$.

\begin{lemma}[Rapid modes]\label{lem:modes}
For all integers $a,r\ge0$ and all $T_0>0$ there is a constant $C$ such that for all large $\nu$, all $T\in[T_0,1]$ and all smooth $b$ on $\T^6$
\begin{gather*}
\bigl|\exp(m^{-1}\cD_\eps^2)(b-\av b_\zeta)\bigr|_r\le C\eps^a|b|_{r+a+7},\qquad
\bigl|\exp(Tm\cD_\eps^2)(b-\av b_\sigma)\bigr|_r\le C\eps^a|b|_{r+a+7} .
\end{gather*}
\end{lemma}

\begin{proof}
Let $\hat b_{\mathbf k}$ be the Fourier coefficients of $b$, with $\mathbf k=(k_x,k_y,k_z,k_\theta,k_\sigma,k_\zeta)\in\Z^6$. We have $|\hat b_{\mathbf k}|\le C(1+|\mathbf k|)^{-(r+a+7)}|b|_{r+a+7}$. In the first case only coefficients with $k_\zeta\ne0$ occur. They are multiplied by a number that is at most $\exp(-4\pi^2m^{-1}(mk_\zeta+\eps k_z)^2)$. If $|k_z|\le1/(2\eps)$, then $|mk_\zeta+\eps k_z|\ge m/2$, and this number is at most $e^{-\pi^2m}\le\eps^a$. If $|k_z|>1/(2\eps)$, then $(1+|\mathbf k|)^{-a}\le(2\eps)^a$. Since $\sum_{\mathbf k}(1+|\mathbf k|)^r(1+|\mathbf k|)^{-r-7}<\infty$ in dimension six, the first estimate follows. In the second case only coefficients with $k_\sigma\ne0$ occur, the factor is at most $\exp(-4\pi^2Tm(k_\sigma+\eps k_x)^2)$, and we distinguish in the same way whether $|k_x|\le1/(2\eps)$. In the first of these cases the factor is at most $e^{-\pi^2T_0m}$.
\end{proof}

So at the end of a short wait we may replace the lifted field by its mean over $\zeta$, and at the end of the long wait by its mean over $\sigma$. We shall see in Section~\ref{sec:stage} that the error is negligible. We first study the evolution with these replacements.

\subsection{The list evolution}
Suppose that at the start of a pulse the lifted field does not depend on $\zeta$. We write it as $(\eps X,Y,Z)$. The scaling of the first component is essential, because a slide has the gradient $\eps^{-1}W'(\sigma)$ in the direction $x$. We describe the evolution of the \emph{registers} $(X,Y,Z)$, which are functions of $(x,y,z,\theta,\sigma)$. Let $e\in\{\eps,0\}$, and let $\cD_e$ and $\cU_e$ be given by~\eqref{eq:De} and~\eqref{eq:U} with $e$ in place of $\eps$, while $m$, $K$ and $k$ are kept.
\begin{enumerate}
\item[(P)] In a pulse $\pm V$ let $b$ solve~\eqref{eq:pulse} with $e$ in place of $\eps$ and $b(0)=(eX,Y,Z)$, and let $X$ solve
\begin{equation}\label{eq:X}
\partial_tX=\pm g\Bigl(KD\av{\cU_xb_y-\cU_yb_x}_\zeta-\partial_z\av{\cU_zb_x-\cU_xb_z}_\zeta\Bigr)+m^{-3}\cD_e^2X .
\end{equation}
The new registers are $X(1)$, $\av{b_y(1)}_\zeta$ and $\av{b_z(1)}_\zeta$.
\item[(W)] In a short wait each register is multiplied by $\exp(m^{-1}\cD_e^2)$.
\item[(S)] In a slide each register $q$ satisfies $\partial_tq=-gW\partial_zq+m^{-1}\cD_e^2q$, where the equation for $Z$ has the additional term $g\,W'(\sigma)X$ on the right.
\item[(L)] In the long wait of length $T$ each register is multiplied by $\exp(Tm\cD_e^2)$ and then replaced by its mean over $\sigma$.
\end{enumerate}
For $e=\eps$ we call this the \emph{exact}, and for $e=0$ the \emph{reduced} evolution. If the lifted field at the beginning satisfies $\cD_\eps\cdot(\eps X,Y,Z)=0$, then the exact evolution is the evolution of the lifted field with the replacements described above. To see this for~(P), note that by~\eqref{eq:curl} the right side of~\eqref{eq:pulse} is $\pm g\curl_{\cD_\eps}(\cU_\eps\times b)$ plus diffusion. We take the mean over $\zeta$ of the first component. This removes the term with $m\partial_\zeta$, and after division by $\eps$ we get~\eqref{eq:X}. In (S) the lifted field does not depend on $\zeta$, and $\eps^{-1}W'b_x=W'X$. All steps preserve $\cD_\eps\cdot b=0$. We use the rules (P)--(L) for all registers, also without this condition. Then both evolutions are linear in the initial registers.

In the following two lemmas the list and $\delta$ are fixed, and $c=c_{k,J}$ with $k=1/K$ and $J=J_\nu$. So these functions are bounded in every norm $|\cdot|_r$.

\begin{lemma}[Comparison]\label{lem:compare}
For every $r$ there are $r'$, $a$ and $C$ such that for all large $\nu$ and all initial registers $(X,Y,Z)$ the following holds. All registers, also during the steps, and all lifted fields $b$ in {\rm(P)} are bounded in $|\cdot|_r$ by $Cm^a|(X,Y,Z)|_{r'}$, both in the exact and in the reduced evolution. The differences between the exact and the reduced evolution are bounded by $C\eps m^a|(X,Y,Z)|_{r'}$.
\end{lemma}

\begin{proof}
The list is finite, so it suffices to consider one step. Up to the factor $\mp g$, the coefficients of $\partial_\sigma$, $\partial_x$, $\partial_\theta$, $\partial_y$, $\partial_\zeta$ and $\partial_z$ in the transport term of~\eqref{eq:pulse} are
\[
\cU_x,\quad e\,\cU_x,\quad eK\,\cU_y,\quad e\,\cU_y,\quad m\,\cU_z,\quad e\,\cU_z ,
\]
and the matrix in the stretching term consists of derivatives $\cD_{e,i}\cU_j$. Since $\cU_x$ and $\cU_y$ are $O(1/m)$, $\cU_z=O(eK/m^2)$ and $\eps K\to0$, all these functions are bounded in every norm $|\cdot|_r$. So Lemma~\ref{lem:lin}(b) gives $|b(t)|_r\le C|b(0)|_r$. Equation~\eqref{eq:X} then bounds $X$, with a factor $CK=Cm^6$ and the loss of one derivative. Waits do not increase $|\cdot|_r$. In a slide, $W$ and $W'$ are bounded in every norm. We first bound $X$ and $Y$ and then $Z$.

For the differences, insert the reduced solution into the exact equation. Since
\begin{gather*}
\cD_\eps-\cD_0=\eps\,(\partial_x,KD,\partial_z),\qquad\cU_\eps-\cU_0=(0,0,O(\eps K/m^2)),
\end{gather*}
this leaves an error that is bounded by $\eps m^a$ times a norm of the reduced solution with at most two more derivatives. The initial values in~(P) differ by $(\eps X,0,0)$ and by the difference of the registers that has already been estimated. So Lemma~\ref{lem:lin}(b), applied to the difference, gives the claim for $b$, then for $X$ by~\eqref{eq:X}, and in the same way for (W), (S) and (L).
\end{proof}

\begin{lemma}[Two cancellations]\label{lem:cancel}
For every $r$ there are $r'$, $a$ and $C$ such that for all large $\nu$ the following holds for the exact evolution of the list, including the long wait.
\begin{enumerate}
\item[(a)] Let $q(x,y,\theta)$ be smooth, and start with the lifted field $q\,e_z$. The result does not depend on $z$. Its horizontal components are bounded in $|\cdot|_r$ by $C\eps^2m^a|q|_{r'}$. Its vertical component differs from the one in the reduced evolution by at most $C\eps m^a|q|_{r'}$ in $|\cdot|_r$.
\item[(b)] Let $w(x,y,z)$ be smooth and solenoidal, and start with the lifted field $w$. The result is bounded in $|\cdot|_r$ by $Cm^a|w|_{r'}$. The lifted fields before the end of the long wait are bounded in $|\cdot|_r$ by $C\eps^{-1}m^a|w|_{r'}$.
\end{enumerate}
\end{lemma}

Part (b) is not obvious. The registers of $w$ are $(w_x/\eps,w_y,w_z)$, and a slide can turn $w_x$ into a vertical field of size $w_x/\eps$. The lemma says that up to smaller terms this large field has mean zero over $\sigma$.

\begin{proof}
Let $\cR(\sigma,\zeta)=(-\sigma,\zeta+\frac12)$, acting on the variables $\sigma$ and $\zeta$ only. Since $c$ is odd in $\sigma$, the components of $\cU_0$ satisfy $\cU_x\circ\cR=-\cU_x$, $\cU_y\circ\cR=\cU_y$ and $\cU_z=0$. We say that a field $b$ has type $+$ if $b_x\circ\cR=b_x$, $b_y\circ\cR=-b_y$, $b_z\circ\cR=-b_z$, and that it has type $-$ if the three signs are reversed. Registers have type $\pm$ if the field $(X,Y,Z)$ has. We claim that the reduced evolution preserves each of the two types.

In the reduced equation~\eqref{eq:pulse} the transport operator is $\cU_x\partial_\sigma$, which commutes with the composition with $\cR$. The stretching terms are $m\,b_z\partial_\zeta\cU_x$ for $b_x$, $b_x\partial_\sigma\cU_y+m\,b_z\partial_\zeta\cU_y$ for $b_y$, and zero for $b_z$. For type $+$ the first one is even under $\cR$. In the second one $b_x$ is even and $\partial_\sigma\cU_y$ is odd, $b_z$ is odd and $\partial_\zeta\cU_y$ is even, so it is odd. So if $b$ is a solution of type $+$ at time $0$, then $(b_x\circ\cR,-b_y\circ\cR,-b_z\circ\cR)$ is a solution with the same initial values, and $b$ has type $+$ for all $t$. In~\eqref{eq:X} the products $\cU_xb_y$, $\cU_yb_x$ and $\cU_xb_z$ are even for type $+$, and $X$ stays even. In a slide $W$ is even and $W'$ is odd, so the source $W'X$ of $Z$ is odd. Diffusion and means preserve parity. For type $-$ all signs are reversed. This proves the claim.

(a) The registers $(0,0,q)$ have type $-$. Nothing depends on $z$. In the reduced evolution $X$ is odd in $\sigma$, so its mean after the long wait is zero. By Lemma~\ref{lem:compare} the mean of $X$ in the exact evolution is $O(\eps m^a|q|_{r'})$, and the physical component $\eps X$ has another factor $\eps$. For the second component we use the exact equation. The second component of $\curl_{\cD_\eps}$ in~\eqref{eq:curl}, averaged over $\zeta$, gives in a pulse
\begin{equation}\label{eq:ymean}
\partial_t\av{b_y}_\zeta=\mp g\,(\partial_\sigma+\eps\partial_x)\av{\cU_xb_y-\cU_yb_x}_\zeta+m^{-3}\cD_\eps^2\av{b_y}_\zeta .
\end{equation}
The term with $\partial_z$ vanishes. We take the mean over $\sigma$. Then $\partial_\sigma$ disappears. In the reduced evolution the function $\cU_xb_y-\cU_yb_x$ is odd under $\cR$ for type $-$, so its mean over $\sigma$ and $\zeta$ is zero. In the exact evolution this mean is therefore $O(\eps m^a|q|_{r'})$ by Lemma~\ref{lem:compare}, and~\eqref{eq:ymean} contributes another factor $\eps$. In slides and waits the mean of $Y$ over $\sigma$ solves a heat equation without a source. Since it is zero at the start, it is $O(\eps^2m^a|q|_{r'})$ at the end. The statement on the vertical component is part of Lemma~\ref{lem:compare}.

(b) The registers at the start are $(w_x/\eps,w_y,w_z)=(w_x/\eps,0,0)+(0,w_y,w_z)$. In the reduced evolution the first part has type $+$, since it does not depend on $\sigma$. So after the long wait its $Y$ and $Z$ are zero, and $X$ is $O(\eps^{-1}m^a|w|_{r'})$. The second part gives registers $O(m^a|w|_{r'})$. By Lemma~\ref{lem:compare} the exact evolution differs from this by $\eps\cdot O(m^a\eps^{-1}|w|_{r'})$. So at the end $Y$ and $Z$ are $O(m^a|w|_{r'})$, and so is the physical component $\eps X$. The last statement follows from the first part of Lemma~\ref{lem:compare}.
\end{proof}

\section{The reduced evolution of a vertical field}\label{sec:reduced}

We now show that the reduced evolution of $p^k e_z$ follows the algebra of Section~\ref{sec:controls} up to errors $O(1/m)$, and choose the targets $J_\nu$ so that the mean flux is right up to rapid errors. All functions in this section are independent of $z$. We replace $1/m$ by a parameter $\mu\in[0,1]$ and treat $k\in[0,k_0]$ as a second parameter, independent of $\mu$. The \emph{model with parameter $\mu$} is the following evolution of pairs $(Z,h)$ of functions of $(x,y,\theta,\sigma)$. It starts with $(p^k,0)$ and goes through the same list.
\begin{enumerate}
\item[(P)] In a pulse of sign $\pm$ let $b$ be the solution of
\begin{align*}
\partial_tb_x&=\pm g\,\delta\bigl(2\pi\cos(2\pi\zeta)\,b_z-\mu\sin(2\pi\zeta)\,\partial_\sigma b_x\bigr)+(\mu^3\partial_\sigma^2+\mu\partial_\zeta^2)b_x,\\
\partial_tb_y&=\pm g\bigl(-2\pi\lambda c\sin(2\pi\zeta)\,b_z+\mu\lambda(\partial_\sigma c)\cos(2\pi\zeta)\,b_x-\mu\delta\sin(2\pi\zeta)\,\partial_\sigma b_y\bigr)+(\mu^3\partial_\sigma^2+\mu\partial_\zeta^2)b_y,\\
\partial_tb_z&=\mp g\,\mu\delta\sin(2\pi\zeta)\,\partial_\sigma b_z+(\mu^3\partial_\sigma^2+\mu\partial_\zeta^2)b_z
\end{align*}
with $b(0)=(0,-\gamma\mu\,\partial_\sigma h,Z)$, and let
\begin{equation}\label{eq:h}
\partial_th=\pm\frac g\gamma\av{\delta\sin(2\pi\zeta)\,b_y-\lambda c\cos(2\pi\zeta)\,b_x}_\zeta+\mu^3\partial_\sigma^2h .
\end{equation}
The new pair is $(\av{b_z(1)}_\zeta,h(1))$.
\item[(W)] In a short wait $Z$ and $h$ are multiplied by $\exp(\mu\partial_\sigma^2)$.
\item[(S)] In the slide for $\OV(\alpha)$ we have $\partial_tZ=g\,\alpha\,s\,Dh+\mu\partial_\sigma^2Z$ and $\partial_th=\mu\partial_\sigma^2h$.
\end{enumerate}
Let $\Phi(\mu,J)$ be the sum of the integrals $\int_0^1g(t)\,\alpha\av{s\,h(t)}_\sigma\,dt$ over all slides. It also depends on $k$.

\begin{lemma}\label{lem:model}
The model has the following properties.
\begin{enumerate}
\item[(a)] Let $\mu=1/m$ and $k=1/K$. Then the reduced evolution of the registers $(0,0,p^k)$ is given by
\begin{equation}\label{eq:pot}
X=\frac{\gamma K}m\,Dh,\qquad Y=-\frac\gamma m\,\partial_\sigma h
\end{equation}
and $Z$, with the same lifted fields $b$. After the long wait the vertical component is $p^k+D\,\Phi(1/m,J)$.
\item[(b)] For $\mu=0$ the model follows the list of operations~\eqref{eq:ops}. In a pulse, $b_z=Z$, $b_x=\pm2\pi\delta\,\bar g(t)\cos(2\pi\zeta)Z$ and $b_y=\mp2\pi\lambda\,\bar g(t)\,c\sin(2\pi\zeta)Z$. Each of the two pulses of $\OH(c)$ adds $\frac12cZ$ to $h$, and during the slide for $\OV(\alpha)$ the function $Z$ changes by $\bar g(t)\,\alpha\,s\,Dh$. In particular $\Phi(0,J)=J$.
\item[(c)] For every $r$ there is an $r'$ such that for every $\Gamma$ there is a $C$ for which the following holds for all $k\in[0,k_0]$, $\mu\in[0,1]$ and all targets $J,\tilde J$ with $|J-H|_{12}<1$, $|\tilde J-H|_{12}<1$ and $|J|_{r'},|\tilde J|_{r'}\le\Gamma$. The functions $Z$, $h$ and $b$ at all times are bounded by $C$ in $|\cdot|_r$, and they differ from those for $\mu=0$ by at most $C\mu$. The map $\cE(\mu,J)=\Phi(\mu,J)-J$ satisfies
\begin{equation}\label{eq:gain}
|\cE(\mu,J)|_r\le C\mu,\qquad|\cE(\mu,J)-\cE(\mu,\tilde J)|_r\le C\mu\,|J-\tilde J|_{r'} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Here $m\,\cU_0=(\delta\sin2\pi\zeta,\lambda c\cos2\pi\zeta,0)$ and $\cD_0=(\partial_\sigma,0,m\partial_\zeta)$. So the system in (P) is~\eqref{eq:pulse} for $e=0$, and the initial values agree by~\eqref{eq:pot}. In the reduced evolution $\cD_0\cdot b=0$ at the start of each pulse, because $b_x(0)=0$ and $b_z(0)$ does not depend on $\zeta$, and this is preserved. So we may use~\eqref{eq:curl}. With $\Theta=\cU_xb_y-\cU_yb_x$ we get
\[
\partial_t\av{b_y}_\zeta=\mp g\,\partial_\sigma\av\Theta_\zeta+m^{-3}\partial_\sigma^2\av{b_y}_\zeta,\qquad\partial_tX=\pm gKD\av\Theta_\zeta+m^{-3}\partial_\sigma^2X,
\]
while~\eqref{eq:h} says $\partial_th=\pm g\frac m\gamma\av\Theta_\zeta+m^{-3}\partial_\sigma^2h$. So~\eqref{eq:pot} is preserved in a pulse. It is clearly preserved in waits. In a slide $W'X=\frac{\alpha ms}{\gamma K}\cdot\frac{\gamma K}mDh=\alpha\,s\,Dh$, and the term with $\partial_z$ vanishes. Finally, the mean of $Z$ over $\sigma$ changes only in slides, since the transport term for $b_z$ is a derivative with respect to $\sigma$. There it changes by $D\int_0^1g\alpha\av{sh}_\sigma dt$.

(b) For $\mu=0$ the three equations in (P) decouple and have the stated solutions. We insert them into~\eqref{eq:h} and use $-2\pi\delta\lambda=\gamma$:
\[
\partial_th=\frac{g\bar g}\gamma\bigl(-2\pi\delta\lambda\sin^2(2\pi\zeta)-2\pi\delta\lambda\cos^2(2\pi\zeta)\bigr)cZ=g\,\bar g\,c\,Z .
\]
The sign $\pm$ has cancelled. Since $\int_0^1g\bar g=\frac12$, the claim on pulses follows, and the one on slides is clear. In the slide for $\OV(\alpha)$ the function $h$ is constant, so $\Phi(0,J)$ is the sum of the mean fluxes, which is $J$ by Lemma~\ref{lem:controls}(iv).

(c) In (P) we solve~\eqref{eq:h} after the equations for $b$, and in (S) the equation for $h$ before the one for $Z$. Then all equations are linear systems of the form~\eqref{eq:lin}. Their coefficients are polynomials in $\mu$, $k$, $s$, $c$ and $\partial_\sigma c$. By Lemma~\ref{lem:lin}(b), applied step by step, all functions are bounded in every norm. Now let $J_\rho=J+\rho(\tilde J-J)$. The derivative of a solution with respect to $\mu$ or $\rho$ satisfies the differentiated equation. This is an equation of the same form with an additional source, namely the derivatives of the coefficients multiplied by the solution and its space derivatives of order at most two. (Difference quotients satisfy such equations as well, so the derivatives exist.) So Lemma~\ref{lem:lin}(b) also bounds the derivatives $\partial_\mu$, $\partial_\rho$ and $\partial_\mu\partial_\rho$ of all functions in the model in every norm $|\cdot|_r$. Those that contain $\partial_\rho$ are bounded by $C|\tilde J-J|_{r'}$, because this is true for $\partial_\rho c$ and $\partial_\rho\partial_\sigma c$. Each step of the list costs a fixed number of derivatives, whatever $\Gamma$ is, and the list is finite. So $r'$ depends only on $r$. We integrate $\partial_\mu$ from $0$ to $\mu$ and use $\cE(0,J)=0$. This gives the remaining claims.
\end{proof}

\begin{lemma}[Calibration]\label{lem:calib}
There are targets $J_\nu$ such that $|J_\nu-H|_r\to0$ for every $r$ and $\Phi(1/m,J_\nu)-H$ is rapid, where $k=1/K$.
\end{lemma}

\begin{proof}
Let $J^{(0)}=H$ and $J^{(i+1)}=H-\cE(1/m,J^{(i)})$. For each $r$ we use~\eqref{eq:gain} with $\Gamma=|H|_{r'}+1$. By induction on $i$, for each fixed $i$ and all large $\nu$ these targets are defined, $|J^{(i)}-H|_r=O(1/m)$ and
\[
|J^{(i+1)}-J^{(i)}|_r=O(m^{-i-1})\qquad\text{for every }r .
\]
Moreover $\Phi(1/m,J^{(i)})-H=J^{(i)}-J^{(i+1)}$. So there are numbers $\nu_1<\nu_2<\cdots$ such that for all $\nu\ge\nu_i$ we have $|\Phi(1/m,J^{(i)})-H|_i\le m^{-i}$ and $|J^{(i)}-H|_i\le1/i$. Let $J_\nu=J^{(i)}$ for $\nu_i\le\nu<\nu_{i+1}$.
\end{proof}

The physical list has the same length for all $\nu$. The iteration changes only the functions $c$.

\section{One stage}\label{sec:stage}

\begin{lemma}\label{lem:stage}
Consider stage $n$ with everything from earlier stages fixed, and suppose that all insertions of depth less than $n$ have the property in Lemma~\ref{lem:motion}(c). Let $f$ be a smooth density with mean zero and $\|f\|<2$ for which~\eqref{eq:jet} holds in all insertion slots of depth $n$, and let $h_0>0$. Then masks, lists and $\delta$ can be chosen such that Lemma~\ref{lem:motion}(c) applies to the insertions of depth $n$ and the following holds as $\nu\to\infty$ for the velocity $u^n$, the resistance $\eta=m\eps^2$ and the solution $B$ of~\eqref{eq:ind} with $B(0)=f\,e_z$:
\begin{enumerate}
\item[(i)] $\sup_t\|B(t)\|<20000$ for all large $\nu$;
\item[(ii)] $\eta\int_0^1\|\nabla B\|^2dt<h_0$ for all large $\nu$;
\item[(iii)] $\|B(1)-(f+\partial_xF)e_z\|\to0$;
\item[(iv)] $\eta^{-1/2}\sup|B_\hor|\to0$, where $B_\hor$ is the horizontal part of $B$ and the supremum is taken over $\T^3$ and the child slots of depth $n$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Choices.} The number of insertion slots of depth $n$ is known, and so are the functions $H$ of Lemma~\ref{lem:profiles}. First we choose the masks such that
\begin{equation}\label{eq:longbudget}
\sum\tfrac12\,|\partial_\theta H|_0^2\int_\T(\chi-1)^2\,d\sigma<\frac{h_0}4 ,
\end{equation}
where the sum is over the insertion slots of depth $n$. Then we fix the lists from Lemma~\ref{lem:controls}. Let $C_2$ be a bound for $2\pi(|p^k|_0+1)(1+|c_{k,J}|_0)$ for all controls, all $k\le k_0$ and all $J$ close to $H$ in some norm $|\cdot|_{r'}$. It does not depend on $\delta$. We choose $\delta$ such that
\begin{equation}\label{eq:delta}
C_1\delta\le\tfrac12,\qquad C_2\delta\le1,\qquad\sum\tfrac12(C_2\delta)^2<\frac{h_0}4,
\end{equation}
where the sum is over all short waits in the insertions of depth $n$. Finally we take $J_\nu$ from Lemma~\ref{lem:calib}. From now on $\nu\to\infty$.

\emph{Step 1. Bounds for each slot.} In the normalized time of each slot, let $b$ solve~\eqref{eq:ind} with an additional source $\src$. We claim that $|b(t)|_r\le CN^a(|b(0)|_r+\int_0^t|\src|_r)$, where $C$ and $a$ depend on $r$ but not on $\nu$. In the slots that are not in the middle half of an insertion of depth $n$, we claim this with $m^a$ in place of $N^a$, and also if $\eta$ is replaced by $0$ in the equation. For waits this is clear. For main shears, extra shears and slides we use Lemma~\ref{lem:shear}, since the norms $|\cdot|_{r+1}$ of their profiles are at most $CK^{r+1}$ or $CL^{r+1}$. For pulses we use Lemma~\ref{lem:lin}(c), since $|\nabla V|$ is bounded and $|V|_{r+1}\le CN^{r+1}$. The insertions of smaller depth do not depend on $\nu$, and we use Lemma~\ref{lem:lin}(b).

\emph{Step 2. Removing rapid modes.} Let $B^\sharp$ be the field that evolves like $B$, except that at the end of each short wait in an insertion of depth $n$ the lifted field is replaced by its mean over $\zeta$, and at the end of each long wait by its mean over $\sigma$. Here the field is lifted at the start of the middle half of the slot as described in Step~3. We shall see there that the lifted fields of $B^\sharp$ at the start of all waits are in $\cP$. By Lemma~\ref{lem:modes} the evaluations of the removed parts are negligible. By Step~1 each of them stays negligible in all later slots. So $B-B^\sharp$ is negligible, uniformly in time. In particular it does not affect (i)--(iv), and it suffices to prove them for $B^\sharp$.

\emph{Step 3. Form of the field.} We divide $[0,1]$ into \emph{pieces}. These are the slots of the main shears and their inverses, the whole insertion slots of depth less than $n$, the idle child slots and, in each insertion slot of depth $n$, the first quarter, the middle half and the last quarter. We claim that at the beginning and at the end of each piece, but not necessarily inside it,
\begin{equation}\label{eq:form}
B^\sharp=(p+\tilde p)\,e_z+\tilde w,
\end{equation}
where $p(x,y)$ is the density of the formal evolution, $\tilde p(x,y)$ is rapid, and $\tilde w(x,y,z)$ is solenoidal and in $\eps^2\cP$. This is true at time zero with $\tilde p=0$ and $\tilde w=0$.

\emph{Pieces without new small motions.} These are all pieces except the middle halves. Consider the evolution with $\eta=0$ of $(p+\tilde p)e_z$. By Lemma~\ref{lem:motion}(c) and the definition of the formal evolution, at the end of the piece it is $(p'+\tilde p')e_z$, where $p'$ is the next density of the formal evolution and $\tilde p'$ is $\tilde p$ or $\tilde p$ transported by a shear. By Step~1, $\tilde p'$ is rapid, and during the piece the evolution with $\eta=0$ is in $\cP$. The difference between the evolutions with $\eta>0$ and with $\eta=0$ solves the equation with $\eta>0$ with initial value zero and a source that is at most $\eta\Delta$ of a function in $\cP$. Since $\eta=m\eps^2$, this difference is in $\eps^2\cP$, by Step~1. The evolution of $\tilde w$ stays in $\eps^2\cP$ and solenoidal. This proves~\eqref{eq:form} at the end of the piece. It also shows that, during such a piece,
\begin{equation}\label{eq:during}
B^\sharp=\bigl(\text{the evolution of }p\,e_z\text{ with }\eta=0\bigr)+(\text{a rapid family}),\qquad B^\sharp\in\cP .
\end{equation}

\emph{New insertions.} At the start of the middle half we lift the three parts of~\eqref{eq:form} separately. By Lemma~\ref{lem:profiles}, $p$ is the evaluation of $p^k(x,y,\theta)$. The functions $\tilde p(x,y)$ and $\tilde w(x,y,z)$ are regarded as functions that do not depend on $\theta,\sigma,\zeta$. All three lifted fields satisfy $\cD_\eps\cdot b=0$, so $B^\sharp$ is given by their exact evolutions. By Lemma~\ref{lem:cancel}(a) and Lemma~\ref{lem:model}(a) the part with $p^k$ becomes
\[
\bigl(p^k+DH+D(\Phi(1/m,J_\nu)-H)+\eps\cP\bigr)e_z+(\text{horizontal part in }\eps^2\cP).
\]
Here $p^k+DH$ is what the formal evolution prescribes, and the next two terms are rapid by Lemma~\ref{lem:calib}. They do not depend on $z$. By Lemma~\ref{lem:cancel}(a) and Lemma~\ref{lem:compare} the part with $\tilde p$ becomes a rapid vertical field that does not depend on $z$ plus a horizontal field in $\eps^2\cP$. By Lemma~\ref{lem:cancel}(b) the part with $\tilde w$ stays in $\eps^2\cP$. Evaluation at $\theta=Ky$ preserves these classes. The sum of all terms other than vertical fields independent of $z$ is solenoidal, since the whole field is. This proves~\eqref{eq:form} at the end of the middle half. During the middle half the lifted fields of the first two parts are in $\cP$ by Lemma~\ref{lem:compare}, and the one of the third part is in $\eps\cP$ by Lemma~\ref{lem:cancel}(b). So the claim in Step~2 on the fields at the start of the waits holds.

At time one the formal evolution has added $\partial_xF$, by Lemma~\ref{lem:tree}(a), and~\eqref{eq:form} gives~(iii). In an idle child slot of depth $n$ the horizontal part of $B^\sharp$ comes from $\tilde w$ alone and is in $\eps^2\cP$. Since $\eps^2m^a\eta^{-1/2}=\eps m^{a-1/2}\to0$ for every $a$, this proves~(iv).

\emph{Step 4. Energy.} In pieces without new small motions, \eqref{eq:during}, Lemma~\ref{lem:tree}(c) and Lemma~\ref{lem:motion}(c) give $\|B^\sharp\|\le2\cdot5100+o(1)$. Now consider the middle half of an insertion of depth $n$. The contributions of $\tilde p$ and $\tilde w$ to $B^\sharp$ tend to zero uniformly. In the slides and in the pulses, but not in the waits, the lifted field of the main part is, by Lemma~\ref{lem:compare} and Lemma~\ref{lem:model}(c), up to $O(1/m)$ in every norm $|\cdot|_r$ equal to
\begin{equation}\label{eq:leading}
(0,0,Z)\qquad\text{and}\qquad\bigl(\pm2\pi\delta\bar g\cos(2\pi\zeta)Z,\ \mp2\pi\lambda\bar g\,c\sin(2\pi\zeta)Z,\ Z\bigr),
\end{equation}
respectively, with the function $Z$ of the model with $\mu=0$. Indeed, in the slides the horizontal components in~\eqref{eq:pot} are $\eps X\in\eps\cP$ and $Y=O(1/m)$. By Lemma~\ref{lem:controls}(iii), before the last slide $Z$ differs from $p^k$ by at most $1$. During the last slide it is $p^k+\bar g\chi DJ_\nu$, whose evaluation has norm at most $\|p\|+2\|\partial_yP\|+o(1)\le5100+2000+o(1)$, because $DJ_\nu-DH\to0$ uniformly and by Lemma~\ref{lem:tree}(c). The horizontal part of~\eqref{eq:leading} is at most $C_2\delta\le1$. So $\|B^\sharp\|\le7102+o(1)$ in the pulses and slides. Each wait starts with the field at the end of a pulse or of the last slide, and the norm does not increase during the wait. So the same bound holds in the waits. This proves~(i).

\emph{Step 5. Heat.} We use that the root heat is a seminorm, and that for a solution $b$ of the heat equation with resistance $\eta$ on a time interval of length $T$
\begin{equation}\label{eq:wait}
\eta\int\|\nabla b\|^2\,dt\le\min\bigl(\tfrac12\|b(0)\|^2,\ T\eta\,\|\nabla b(0)\|^2\bigr).
\end{equation}
In the pieces without new small motions $B^\sharp\in\cP$, and since $\eta m^a\to0$ for all $a$, the heat tends to zero. In the middle halves the contribution of $\tilde w$ tends to zero, since its lifted fields are in $\eps\cP$. Evaluation and one derivative cost a factor $CN=CmL$, and $\eta^{1/2}mL=m^{3/2}$. The same argument applies to $\tilde p$, whose lifted fields are rapid. It remains to consider the main part. Its lifted fields are bounded in $|\cdot|_1$, apart from the component $\eps X\in\eps\cP$, whose heat tends to zero for the same reason as for $\tilde w$.
\begin{itemize}
\item In a pulse the gradient is at most $CN$, and the heat is at most $m^{-4}\eta\,C^2N^2=C^2/m$.
\item In a slide nothing depends on $\zeta$, so the gradient is at most $CL$, and the heat is at most $m^{-2}\eta\,C^2L^2=C^2/m$.
\item A short wait starts with the second field in~\eqref{eq:leading} with $\bar g=1$ and a remainder $O(1/m)$. By~\eqref{eq:wait} the heat of the remainder is $O(m^{-2})$. The vertical part of~\eqref{eq:leading} does not depend on $\zeta$ and has a gradient of at most $CL$, so by~\eqref{eq:wait} its heat is at most $m^{-2}\eta\,C^2L^2=C^2/m$. Its horizontal part has norm at most $C_2\delta$, and by~\eqref{eq:wait} its heat is at most $\frac12(C_2\delta)^2$.
\item The long wait starts with $(p^k+\chi DJ_\nu)e_z$ and a remainder $O(1/m)$, whose heat is again $O(m^{-2})$. The evaluation of $(p^k+DJ_\nu)e_z$ has a gradient of at most $CK$, and $\eta K^2\to0$. The remaining part is the evaluation of $(\chi(\sigma)-1)DJ_\nu e_z$. Since $L$ is an integer, its norm is at most $|DJ_\nu|_0(\int(\chi-1)^2)^{1/2}$, and $|DJ_\nu|_0\to|\partial_\theta H|_0$. So by~\eqref{eq:wait} its heat is at most $\frac12|\partial_\theta H|_0^2\int(\chi-1)^2+o(1)$.
\end{itemize}
The number of slots does not depend on $\nu$. By~\eqref{eq:longbudget} and~\eqref{eq:delta} the upper limit of the total heat is at most $h_0/2$. This proves~(ii).
\end{proof}

\section{Earlier resistances}\label{sec:older}

Now we compare stage $n\ge2$ with stage $n-1$ at a \emph{fixed} resistance $\eta>0$. The new velocity is $u^n=u^{n-1}+v_\hor+v_{\mathrm{sm}}$. Here $v_\hor$ contains the main and extra shears of depth $n$ and $v_{\mathrm{sm}}$ the pulses and slides of depth $n$. Both vanish outside of the child slots of depth $n-1$.

\begin{lemma}\label{lem:older}
Let $\eta>0$, let $f$ be a smooth density, and let $B_*$ and $B$ be the solutions of~\eqref{eq:ind} with this $\eta$, the initial field $f\,e_z$ and the velocities $u^{n-1}$ and $u^n$. Let $I$ be the union of the child slots of depth $n-1$. As $\nu\to\infty$ at stage $n$, with everything else fixed, we have $\sup_t\|B(t)-B_*(t)\|\to0$ and
\begin{equation}\label{eq:older}
\limsup\Bigl(\eta\int_0^1\|\nabla B-\nabla B_*\|^2dt\Bigr)^{1/2}\le\frac{U_n}{\sqrt\eta}\Bigl(\int_I\|B_{*,\hor}\|^2dt\Bigr)^{1/2} .
\end{equation}
\end{lemma}

\begin{proof}
We may assume that the runs of depth $n$ have direction $x$. Let $\varpi=2\pi K_n$. In each of its slots,
\[
v_\hor=a(t,y)\sin(\varpi y+\phi_0)\,e_x,
\]
where $a$, $\phi_0$ and the slots do not depend on $\nu$, and $a=0$ at the ends of the slot. The field $B_*$ is smooth in space and piecewise smooth in time, and it does not depend on $\nu$. Let $\Psi=v_\hor\times B_*$ and
\[
R=\frac{\curl\Psi}{\eta\varpi^2},\qquad\Psi_0=\frac{\partial_t\Psi}{\eta\varpi^2}-\frac{(\Delta+\varpi^2)\Psi}{\varpi^2},\qquad\text{so that}\quad\partial_tR-\eta\Delta R=\curl\Psi+\curl\Psi_0 .
\]
Since $\Delta+\varpi^2$ annihilates $\sin(\varpi y+\phi_0)$, we have $|(\Delta+\varpi^2)\Psi|_0=O(\varpi)$. So $|\Psi_0|_0\to0$ and $|R|_0=O(1/\varpi)$. The difference $b=B-B_*-R$ satisfies $b(0)=0$ and
\[
\partial_tb=\eta\Delta b+\curl\bigl(u^n\times b+u^n\times R+v_{\mathrm{sm}}\times B_*-\Psi_0\bigr).
\]
By Lemma~\ref{lem:motion}(b), $v_{\mathrm{sm}}\to0$ uniformly. So~\eqref{eq:stab} shows that $\sup_t\|b\|\to0$ and $\int_0^1\|\nabla b\|^2dt\to0$. This proves the first claim, and it remains to compute $\nabla R$. By~\eqref{eq:curl},
\[
\curl\Psi=(B_*\cdot\nabla)v_\hor-(v_\hor\cdot\nabla)B_*=\varpi\,a\cos(\varpi y+\phi_0)\,B_{*,y}\,e_x+O(1).
\]
Therefore $\partial_yR=-\eta^{-1}B_{*,y}\,v_\hor+O(1/\varpi)$, and all other derivatives of $R$ are $O(1/\varpi)$. Since $|v_\hor|\le U_n$, \eqref{eq:older} follows.
\end{proof}

So the change of the gradient need not tend to zero, but in the limit it is controlled by the horizontal part of the old field in the slots that are filled now. This is why Lemma~\ref{lem:stage}(iv) is needed.

\section{The construction}\label{sec:construction}

We now choose the stages. Let $f^0(x,y)=\sqrt2\sin(2\pi x)$, so that $\|f^0\|=1$. Suppose that $n\ge1$ and that the stages before $n$ have been chosen. For $i<n$ let $B^{i,n-1}$ be the solution of~\eqref{eq:ind} with $\eta=\eta_i$, velocity $u^{n-1}$ and initial field $f^{n-1}e_z$. At stage $n$ we first choose $f^n$ by Lemma~\ref{lem:generic}, such that~\eqref{eq:jet} holds in all insertion slots of depth $n$ and
\begin{equation}\label{eq:fn}
|f^n-f^{n-1}|_n<2^{-n-2} .
\end{equation}
We choose it so close to $f^{n-1}$ that for all $i<n$ and every velocity bounded by $1$ the solutions at $\eta_i$ with the initial fields $f^{n-1}e_z$ and $f^ne_z$ differ by less than $2^{-n}/4$ in the norms
\begin{equation}\label{eq:norms}
\sup_t\|\cdot\|\qquad\text{and}\qquad\Bigl(\eta_i\int_0^1\|\nabla\,\cdot\,\|^2dt\Bigr)^{1/2} .
\end{equation}
This is possible by~\eqref{eq:stab} with $\Psi_1=0$. By~\eqref{eq:fn}, $\|f^n\|\le\frac54<2$. Then we choose masks, lists and $\delta$ by Lemma~\ref{lem:stage} with $h_0=2^{-n}$, and finally $\nu$ so large that the following holds, where $B^{i,n}$ is defined as above with $u^n$, $f^n$ and $i\le n$.
\begin{enumerate}
\item[(0)] The insertions of depth $n$ are defined, that is, $1/K_n\le k_0$ in Lemma~\ref{lem:controls}, the targets $J_\nu$ of Lemma~\ref{lem:calib} exist with $|J_\nu-H|_{12}<1$, and every long wait has length at least $\frac14\ell_{n+1}$. Moreover these insertions have the property in Lemma~\ref{lem:motion}(c).
\item[(1)] $\sup_t\|B^{n,n}(t)\|<20000$, $\ \eta_n\int_0^1\|\nabla B^{n,n}\|^2dt<2^{-n}$, $\ \|B^{n,n}(1)-(f^n+\partial_xF)e_z\|<2^{-n}$.
\item[(2)] $\bigl(\int_{I_n}\|B^{n,n}_\hor\|^2dt\bigr)^{1/2}<\frac14\,2^{-n-1}\sqrt{\eta_n}$, where $I_n$ is the union of the child slots of depth $n$.
\item[(3)] $\eta_n<2^{-n}$, and $\eta_n<\eta_{n-1}$ if $n\ge2$. Moreover $|u^1|_0\le\frac12$, and $|u^n-u^{n-1}|_0\le2^{-n}$ if $n\ge2$.
\item[(4)] $K_nA_n\ge1$ and, with $A_{n+1}=1/(1000K_n)$, $\ 200\,Q_{n+1}A_{n+1}\le1$, $\ U_{n+1}\le2^{-n-1}/100$ and $20001\,U_{n+1}<\frac14\,2^{-n-1}\sqrt{\eta_i}$ for all $i<n$.
\item[(5)] For all $i<n$ the difference $B^{i,n}-B^{i,n-1}$ is less than $2^{-n}$ in both norms~\eqref{eq:norms}.
\end{enumerate}

\begin{lemma}\label{lem:possible}
At every stage all sufficiently large $\nu$ satisfy {\rm(0)--(5)}.
\end{lemma}

\begin{proof}
(0) holds by Lemma~\ref{lem:calib} and Lemma~\ref{lem:motion}(c), since $C_1\delta\le\frac12$ by~\eqref{eq:delta} and since $1/K_n$ and the total length of the pulses, short waits and slides tend to zero. By (0) at the earlier stages Lemma~\ref{lem:stage} applies, and (1) and (2) follow from it. (3) holds because $\eta=\nu^24^{-\nu}\to0$, $U_1=0.006$, $U_n\le2^{-n}/100$ for $n\ge2$, and the speeds of the pulses and slides tend to zero. (4) says that $K_n$ is large in terms of quantities that are already known. Note that $\eta_n$ itself does not occur in it. For (5) let $i<n$. By~(3) all velocities are bounded by $1$. We first keep the initial field $f^{n-1}e_z$ and use Lemma~\ref{lem:older} with $\eta=\eta_i$ and $B_*=B^{i,n-1}$. If $i=n-1$, then by (2) at stage $n-1$ and $U_n\le1$ the right side of~\eqref{eq:older} is less than $2^{-n}/4$. If $i<n-1$, then (1) at stage $i$ and (5) at the stages $i+1,\dots,n-1$ give $\sup_t\|B_*\|\le20000+\sum_l2^{-l}\le20001$, and by (4) at stage $n-1$ the right side of~\eqref{eq:older} is again less than $2^{-n}/4$. So for large $\nu$ the change is less than $2^{-n}/2$ in both norms. Replacing $f^{n-1}$ by $f^n$ costs less than $2^{-n}/4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, except for {\rm(b)}]
The velocities $u^n$ are continuous and solenoidal. By (3) they converge uniformly to a continuous $u$ with $\div u=0$ and $|u|\le1$. By~\eqref{eq:fn} the densities $f^n$ converge with all derivatives to a smooth function $f$ with mean zero, and $\|f\|\ge1-\frac14>0$. This proves (a) and~(c). By Lemma~\ref{lem:wp} there is exactly one energy solution $B^j$ for $\eta_j$, $u$ and $f\,e_z$, and it is the limit of $B^{j,n}$ as $n\to\infty$ in both norms~\eqref{eq:norms}. By~(5)
\[
\sup_t\|B^j(t)-B^{j,j}(t)\|\le\sum_{n>j}2^{-n}=2^{-j},\qquad\Bigl(\eta_j\int_0^1\|\nabla B^j-\nabla B^{j,j}\|^2dt\Bigr)^{1/2}\le2^{-j} .
\]
Together with (1) this gives
\begin{gather*}
\sup_t\|B^j(t)\|\le20001,\qquad\Bigl(\eta_j\int_0^1\|\curl B^j\|^2dt\Bigr)^{1/2}\le2^{-j/2}+2^{-j},\\
\|B^j(1)-(f+\partial_xF)e_z\|\le2\cdot2^{-j}+\|f^j-f\| .
\end{gather*}
Since $\partial_xF=\frac{2\pi}{3000}\cos(2\pi x)$, this proves (d), (e) and~(f).
\end{proof}

\section{Particle paths}\label{sec:paths}

It remains to prove (b) for the velocity $u$ constructed in Section~\ref{sec:construction}. Paths through every point exist by Peano's theorem, since $u$ is continuous and bounded. We show that they return and are unique.

\subsection{Removing the insertions}
Let $u_\hor$ be the velocity that is equal to $u$ outside of the insertion slots of all depths and zero in the insertion slots. It is continuous, since all velocities vanish at the ends of the slots and the speeds in the runs of depth $j$ tend to zero uniformly as $j\to\infty$. Let $\xi$ be a path of $u$. By Lemma~\ref{lem:motion}(a) and uniqueness for smooth velocities, $\xi$ returns in each insertion slot to the point where it entered, so the integral of $u(s,\xi(s))$ over each of these slots is zero. Define $\xi_\hor$ by replacing $\xi$ in each insertion slot by its constant value at the beginning of the slot. Since the insertion slots are disjoint and $u$ is bounded,
\[
\xi_\hor(t)=\xi_\hor(0)+\int_0^tu_\hor(s,\xi_\hor(s))\,ds ,
\]
so $\xi_\hor$ is a path of $u_\hor$, and $\xi_\hor(1)-\xi_\hor(0)=\xi(1)-\xi(0)$. Conversely $\xi$ is determined by $\xi_\hor$, since in each insertion slot the smooth velocity determines $\xi$ from its value at the beginning. If two paths of $u$ meet at some time, then the corresponding paths of $u_\hor$ meet at the same time. This is clear outside of the insertion slots. If they meet in an insertion slot, they agree in this slot. So it suffices to prove that every path of $u_\hor$ returns and that two paths of $u_\hor$ that meet are equal.

The velocity $u_\hor$ consists of the main shears alone. At each time at most one of them is active, so $|u_\hor|\le0.006$. The height $z$ is constant on its paths, and we omit it. Distances in $\R^2$ are measured by the sum of the absolute values of the coordinates.

\subsection{Localization}
Consider a window of depth $j$ for the strip $q$, in a run of direction $x$.

\begin{lemma}\label{lem:local}
In the child slot of this window the $y$-component of $u_\hor$ vanishes at all points with $d(x,q/Q_j)\ge3/Q_j$.
\end{lemma}

\begin{proof}
For $j=1$ there are no such points, since $d\le\frac12$. Let $j\ge2$. The child itself has the cutoff $\hat\kappa(x)$. The other shears in the direction $y$ in this slot belong to runs of depth $i+1$ with $i=j+2,j+4,\dots$. The set $E$ of the child lies in the strip $d(x,q/Q_j)\le1/Q_j+A_j$. For its descendants, a shear in direction $y$ does not change this strip, and a shear of depth $i'$ in the direction $x$ widens it by at most $A_{i'}$. So the set $E$ of the run of depth $i$ above lies in the strip of half-width $1/Q_j+A_j+\sum_{i'\ge j+2}A_{i'}$. The run of depth $i+1$ is not idle only if its strip, of half-width $1/Q_i$, meets this set. Its cutoff then vanishes at distance $3/Q_i$ from the center of that strip. So in all cases the shear vanishes outside of the strip with half-width
\[
\frac1{Q_j}+A_j+\sum_{i'\ge j+2}A_{i'}+\frac4{Q_{j+2}}<\frac3{Q_j},
\]
since $A_{i+1}\le A_i/1000$, $200Q_jA_j\le1$ and $Q_{j+2}\ge2^{80}Q_j$. By continuity this also holds at the times that lie in child slots of all depths.
\end{proof}

Let $M_j$ be the supremum of the distances between two positions of a path of $u_\hor$ in the same run of depth $j$, over all paths and all such runs. Since $|u_\hor|\le0.006$,
\begin{equation}\label{eq:crude}
M_j\le0.006\,\ell_j,\qquad M_{j+1}\le\frac{0.006\,\ell_j}{12Q_j}\le\frac{0.001}{Q_j} .
\end{equation}
Consider a path that passes through a whole window of depth $j$ as above. We call the window \emph{active} for this path if $d(x,q/Q_j)<4/Q_j$ at the beginning of its child slot. \emph{In a window that is not active the path returns.} Indeed, by~\eqref{eq:crude} it stays at $d(x,q/Q_j)>3/Q_j$ during the child slot, so $y$ is constant there by Lemma~\ref{lem:local}. The velocity in the direction $x$ in this slot comes from pairs of main shears and their inverses, which depend only on $y$. For constant $y$ its integral over the child slot is zero. So the path returns in the child slot, and the main shear at the beginning of the window and its inverse at the end cancel.

\begin{lemma}\label{lem:displ}
We have $M_j\le73A_j$ for all $j$, and every path of $u_\hor$ returns in every whole run and in every whole window.
\end{lemma}

\begin{proof}
Consider a path in a run of depth $j$ and direction $x$, and start at any time in this run. Suppose that the distance from the starting position reaches $1/Q_j$ for the first time at a later time $t_1$ in this run. Until then, the center of every active window is at most $5/Q_j$ away from the starting value of $x$, since the path is within $4/Q_j$ of the center at some time. So there are at most $11$ such centers and at most $33$ active whole windows before $t_1$. In addition there are at most two windows that are only partly traversed. In each of these windows, or in a part of it, the path moves by at most $2A_j+M_{j+1}$, and in the other whole windows it returns. By~\eqref{eq:hier} and~\eqref{eq:crude} the distance at time $t_1$ is at most
\begin{equation}\label{eq:35}
35(2A_j+M_{j+1})\le35\cdot\frac{0.01+0.001}{Q_j}<\frac1{Q_j} ,
\end{equation}
a contradiction. So the distance stays below $1/Q_j$ during the whole run, and the same count gives $M_j\le35(2A_j+M_{j+1})$. We iterate this. By~\eqref{eq:crude}, $35^lM_{j+l}\to0$ as $l\to\infty$. Since $A_{j+l}\le1000^{-l}A_j$, we get $M_j\le70A_j/(1-0.035)<73A_j$.

Now let $\Lambda_j$ be the supremum of the distances between the positions of a path at the beginning and at the end of a whole run of depth $j$. In a whole window the path moves from a point $X$ to $S_w^{-1}(S_w(X)+e)$, where $e$ is its displacement in the child slot, $|e|\le\Lambda_{j+1}$. The Lipschitz constant of $S_w^{-1}$ is at most
\begin{equation}\label{eq:lip}
1+2\pi K_jA_j+2Q_{j-1}A_j\le7.3\,K_jA_j ,
\end{equation}
where the last term on the left is absent for $j=1$. Here we have used that $|\kappa'|\le2Q_{j-1}$, $K_jA_j\ge1$ and $Q_{j-1}A_j\le Q_jA_j\le1/200$. By the first part of the proof there are at most $33$ active windows in the run. Hence $\Lambda_j\le241\,K_jA_j\Lambda_{j+1}$. We iterate this and use $K_iA_{i+1}=1/1000$ and $\Lambda_l\le M_l\le73A_l$:
\[
\Lambda_j\le73A_l\prod_{i=j}^{l-1}241\,K_iA_i=73A_j\prod_{i=j}^{l-1}241\,K_iA_{i+1}=73A_j\,(0.241)^{l-j}\to0\qquad(l\to\infty).
\]
So $\Lambda_j=0$ for all $j$, and then every whole window returns as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}{\rm(b)}]
The interval $[0,1]$ is the run of depth one. So by Lemma~\ref{lem:displ} every path of $u_\hor$ returns at time one.

Let $t\in[0,1]$. If $t$ lies in a run of depth $j$, let $t_j$ be its starting time. Consider the runs of depth $1,\dots,j-1$ that contain it. In each of them the windows before the one that contains $t$ are finished, and by Lemma~\ref{lem:displ} all paths have returned in them. So for every path $\xi$ of $u_\hor$
\begin{equation}\label{eq:descent}
\xi(t_j)=S_{j-1}\circ\dots\circ S_1(\xi(0)),
\end{equation}
where $S_i$ is the main shear of the window of depth $i$ that contains $t$.

Suppose that $t$ is not in child slots of all depths. Then $t$ lies in a first, second or fourth slot of a window, or in an idle slot. By~\eqref{eq:descent} and Lemma~\ref{lem:displ}, $\xi(t)$ is the image of $\xi(0)$ under a composition of finitely many shears, the last of which may be performed only partly. This is a bijection of $\R^2$ that does not depend on the path. If $t$ lies in child slots of all depths, then $t_j\to t$ since $\ell_j\to0$, and $\xi(t)$ is determined by $\xi(0)$ through~\eqref{eq:descent} and continuity. So a path of $u_\hor$ is determined by its value at time zero.

Now let $\xi$ and $\tilde\xi$ be two paths of $u_\hor$ with $\xi(t)=\tilde\xi(t)$. In the first case $\xi(0)=\tilde\xi(0)$, because the map is a bijection. In the second case $|\xi(t_j)-\tilde\xi(t_j)|\le2M_j\le146A_j$ for every $j$, by Lemma~\ref{lem:displ}. By~\eqref{eq:descent} and~\eqref{eq:lip}
\[
|\xi(0)-\tilde\xi(0)|\le146A_j\prod_{i=1}^{j-1}7.3\,K_iA_i=146A_1\,(0.0073)^{j-1}\to0\qquad(j\to\infty).
\]
So $\xi(0)=\tilde\xi(0)$ in both cases, and the two paths are equal.
\end{proof}

This completes the proof of Theorem~\ref{thm:main}.

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:main} has been proved formally in Lean~4 (version 4.35.0) with Mathlib. The formal statement is called \texttt{ReturningFlow.returning\_flow\_exists}. It has no hypotheses, and the proof uses no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. It differs from Theorem~\ref{thm:main} only in its form. Functions on the torus are periodic functions on $\R^3$, and integrals are taken over the closed unit cube. The function $f$ is a periodic function of three variables that does not depend on the third. The resistances are numbered from $0$. The energy is the sum of the squares of the $L^2$ norms of the three components, and the uniform bound is a bound for this sum. The weak gradient is part of the data of an energy solution, and its uniqueness for almost every time is part of the statement. The formal statement also says explicitly that $B_0$ is solenoidal and that the limit field is different from $B_0$.

The formal proof follows the same plan but is not a transcription of the text. For instance, it obtains smooth solutions from a finite difference scheme, proves the decay of rapid modes with a maximum principle in place of Lemma~\ref{lem:modes}, uses eight fixed functions to perturb the initial density in Lemma~\ref{lem:generic}, and treats the particle paths without removing the insertions, for which it imposes further upper bounds on the amplitudes. The lemmas in the form given here, the remark on velocities that are Lipschitz in space and the statements about other papers have not been formalized. The proof consists of \texttt{ReturningFlow.lean} with \texttt{ReturningFlow/Foundations.lean}, \texttt{ReturningFlow/Pulses.lean} and \texttt{ReturningFlow/Schedules.lean} (about 29,700 lines), and the statement is in the file \texttt{Challenge/ReturningFlow.lean}. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/94554c4a962879b061649613d4b8f0f072de864e}{\texttt{94554c4a9628}}.

\subsection*{Use of AI}
The question, the theorem and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item In a round of question making that Chris Ozols started, GPT-6.3 Astra (OpenAI) was shown recent preprints and was asked where one of them meets an old question in another field. It asked the question of this paper. It took the separation between a random point and the directions carried with it from~\cite{Hu26}, which is about random walks and not about magnetic fields.
\item In a first try GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) found partial results in the other direction, that is, cases in which the field has to return. In a second try GPT-6.3 Astra found the construction and the theorem of this paper. GPT-6.2 Sol (OpenAI) checked that proof in a separate session.
\item GPT-6.3 Astra wrote the formal statement and a detailed proof for it, GPT-6.2 Sol criticized the statement, and GPT-6.3 Astra wrote the Lean proof.
\item GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work, on the question and again on the result.
\item Claude Opus 5.6 wrote the text of this paper, and GPT-6.3 Astra and Claude Fable 5.2 checked the drafts.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:main} in searches through January 2, 2027, but those searches were not exhaustive. The mechanism of the insertions is old. Moffatt~\cite{Mof74} concluded that the mean electromotive force of a flow in the limit of perfect conductivity cannot be treated satisfactorily without weak diffusion, and the abstract credits Parker~\cite{Par55} with recognizing this. For a recent rigorous use of the alpha effect in a fast dynamo see Coti Zelati, Sorella and Villringer~\cite{CSV25}. We know \cite{Mof74} only from its abstract and Soward's theory of dynamos at large magnetic Reynolds number~\cite{Sow72} only from its bibliographic record. We could not open the full texts of these two papers or Braginsky's work of 1964 on the same subject, and some of them may contain a version of the calculation in Section~\ref{sec:reduced}. We would be glad to hear of any work that we missed.


\begin{thebibliography}{99}

\bibitem{BD25} P. Bonicatto and G. Del Nin, \emph{Well-posedness of the transport of normal currents by time-dependent vector fields}, preprint, 2025. \href{https://arxiv.org/abs/2504.15974}{arXiv:2504.15974}.

\bibitem{BG19} P. Bonicatto and N. A. Gusev, \emph{Non-uniqueness of signed measure-valued solutions to the continuity equation in presence of a unique flow}, Atti Accad. Naz. Lincei Rend. Lincei Mat. Appl. \textbf{30} (2019), no.~3, 511--531. \href{https://doi.org/10.4171/RLM/858}{doi:10.4171/RLM/858}. \href{https://arxiv.org/abs/1809.10216}{arXiv:1809.10216}.

\bibitem{CS26} R. Colombo and M. Sorella, \emph{On the optimal uniqueness of signed solutions for the continuity equation with Sobolev velocity fields}, preprint, 2026. \href{https://arxiv.org/abs/2612.02149}{arXiv:2612.02149}.

\bibitem{CSV25} M. Coti Zelati, M. Sorella and D. Villringer, \emph{Alpha-unstable flows and the fast dynamo problem}, preprint, 2025. \href{https://arxiv.org/abs/2504.00855}{arXiv:2504.00855}.

\bibitem{DFLM26} G. Del Nin, D. Faraco, S. Lindberg and F. Mengual, \emph{Turbulent dynamos on bounded domains and their generalization to the geometric transport equation}, preprint, 2026. \href{https://arxiv.org/abs/2605.20451}{arXiv:2605.20451}.

\bibitem{DL89} R. J. DiPerna and P.-L. Lions, \emph{Ordinary differential equations, transport theory and Sobolev spaces}, Invent. Math. \textbf{98} (1989), no.~3, 511--547. \href{https://doi.org/10.1007/BF01393835}{doi:10.1007/BF01393835}.

\bibitem{DEIJ22} T. D. Drivas, T. M. Elgindi, G. Iyer and I.-J. Jeong, \emph{Anomalous dissipation in passive scalar transport}, Arch. Ration. Mech. Anal. \textbf{243} (2022), no.~3, 1151--1180. \href{https://doi.org/10.1007/s00205-021-01736-2}{doi:10.1007/s00205-021-01736-2}. We refer to the version \href{https://arxiv.org/abs/1911.03271v3}{arXiv:1911.03271v3}.

\bibitem{DE17} T. D. Drivas and G. L. Eyink, \emph{A Lagrangian fluctuation--dissipation relation for scalar turbulence. Part I. Flows with no bounding walls}, J. Fluid Mech. \textbf{829} (2017), 153--189. \href{https://doi.org/10.1017/jfm.2017.567}{doi:10.1017/jfm.2017.567}. \href{https://arxiv.org/abs/1606.00729}{arXiv:1606.00729}.

\bibitem{Eyi11} G. L. Eyink, \emph{Stochastic flux freezing and magnetic dynamo}, Phys. Rev. E \textbf{83} (2011), no.~5, 056405. \href{https://doi.org/10.1103/PhysRevE.83.056405}{doi:10.1103/PhysRevE.83.056405}. We refer to the version \href{https://arxiv.org/abs/1008.4959v1}{arXiv:1008.4959v1}.

\bibitem{FMN14} F. Flandoli, M. Maurelli and M. Neklyudov, \emph{Noise prevents infinite stretching of the passive field in a stochastic vector advection equation}, J. Math. Fluid Mech. \textbf{16} (2014), no.~4, 805--822. \href{https://doi.org/10.1007/s00021-014-0187-0}{doi:10.1007/s00021-014-0187-0}. We refer to the version \href{https://arxiv.org/abs/1403.0022v1}{arXiv:1403.0022v1}.

\bibitem{Hu26} A. Hu, \emph{Points, flags and analytic observations}, preprint, 2026. \url{https://hexagonmath.org/2612.12809}.

\bibitem{Jaf26} A. Jafari, \emph{Statistical flux freezing with magnetic path-lines in turbulence}, preprint, 2026. \href{https://arxiv.org/abs/2603.22526v2}{arXiv:2603.22526v2}.

\bibitem{Mof74} H. K. Moffatt, \emph{The mean electromotive force generated by turbulence in the limit of perfect conductivity}, J. Fluid Mech. \textbf{65} (1974), no.~1, 1--10. \href{https://doi.org/10.1017/S0022112074001200}{doi:10.1017/S0022112074001200}.

\bibitem{Ozo26} C. Ozols, \emph{Magnetic heating at vanishing resistance in flows with unique particle paths}, preprint, 2026. \url{https://hexagonmath.org/2612.13455}.

\bibitem{Par55} E. N. Parker, \emph{Hydromagnetic dynamo models}, Astrophys. J. \textbf{122} (1955), 293. \href{https://doi.org/10.1086/146087}{doi:10.1086/146087}.

\bibitem{Row25} K. Rowan, \emph{A subsequentially fast dynamo on $\mathbb T^3$}, preprint, 2025. \href{https://arxiv.org/abs/2505.23936}{arXiv:2505.23936}.

\bibitem{Sow72} A. M. Soward, \emph{A kinematic theory of large magnetic Reynolds number dynamos}, Philos. Trans. Roy. Soc. London Ser. A \textbf{272} (1972), no.~1227, 431--462. \href{https://doi.org/10.1098/rsta.1972.0056}{doi:10.1098/rsta.1972.0056}.

\bibitem{Zwe02} E. G. Zweibel, \emph{Ambipolar drift in a turbulent medium}, Astrophys. J. \textbf{567} (2002), no.~2, 962--970. \href{https://doi.org/10.1086/338682}{doi:10.1086/338682}. We refer to the version \href{https://arxiv.org/abs/astro-ph/0107462}{arXiv:astro-ph/0107462}.

\end{thebibliography}
\end{document}